\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Parametric rigidity and non-autonomous cube systems consistent around the four-cube},
 pdfsubject={Parametric and non-autonomous four-dimensionally consistent multiaffine cube equations}}
\usepackage{enumitem}
\setlist{topsep=3pt,partopsep=0pt,parsep=1pt,itemsep=1pt}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\K}{\mathbb K}
\newcommand{\Q}{\mathbb Q}
\newcommand{\GA}{\operatorname{GA}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\declsim}{\sim_{\mathrm{decl}}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\tikzset{
 box/.style={draw,thick,rounded corners=2pt,fill=gray!10,align=center,font=\scriptsize,inner sep=4pt},
 leaf/.style={draw,thick,rounded corners=2pt,fill=white,align=center,font=\scriptsize,inner sep=4pt},
 finalbox/.style={draw,very thick,rounded corners=2pt,fill=gray!22,align=center,font=\scriptsize\bfseries,inner sep=5pt}}
\title{Parametric rigidity and non-autonomous cube systems\\
consistent around the four-cube}
\author{Kristoffer Josefsson\thanks{Lean~4 formalization: \url{https://github.com/kejace/boll3d-cube-systems}.}}
\date{13 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We investigate parameter-dependent and non-autonomous eight-face multiaffine
systems on the three-cube that are consistent around the four-cube, extending
the autonomous classification of~\cite{Josefsson2026} toward a three-dimensional
analogue of Adler--Bobenko--Suris spectral deformations and Boll's asymmetric
quad systems~\cite{ABS2003,ABS2009,Boll2011,Boll2012}.

First, we establish a diagonal specialization bridge from Zariski-generically
consistent polynomial parametric rules to the autonomous list and prove exact
all-order smooth-at-diagonal deformation laws across all seven irreducible
autonomous families, matching exact first-order tangent-dimension computations.
Second, allowing degeneration on parameter diagonals, we prove a complete
bilinear Miwa $2$-cocycle theorem over every infinite field (without square
roots or algebraic closure), unifying singular-diagonal Date--Jimbo--Miwa
discrete BKP with non-gauge smooth-at-diagonal Miwa rules, alongside a sharp
four-face versus parametric dichotomy in the degree-$\le2$ $(-,-,-)$ sector.
Third, we prove two complementary unconditional rigidity theorems for
Schwarzian BKP---in the $14$-dimensional $\mathrm{SL}_2$-invariant space over
arbitrary parameter sets (including elliptic curves) and, dropping
$\mathrm{SL}_2$-invariance altogether, on the three $(\mathbb Z/2)^3$-orbits of
$\mathrm{sBKP}$---supported by exact rational tangent-rank and finite-field
probes. Finally, placing eight independent equations on the facets of
$\{0,1\}^4$, we classify the $10$-dimensional eight-face Miwa cocycle-gauge
torus, construct a $9$-dimensional $\mathrm{PGL}_2^3$ two-twist eight-face
$\mathrm{sBKP}$ family contrasted with unconditional projective rigidity of
single-twist $\mathrm{sBKP}^\gamma$, characterize the $142/256$ pure-affine
eight-face ($16/16$ opposite-equal) systems and the exact two-orientation
affine--edge-quadric coupling law ($12$ mixed and $4$ pure-edge patterns),
construct an eleven-coordinate mixed Miwa--binomial family for arbitrary
antipodal Miwa forms alongside an arbitrary-parameter Miwa--affine obstruction,
classify all $275$ admissible quartic binomial supports into $18$
hyperoctahedral orbits with exact cocycle law $K_1=K_2=K_3=K_4$ over every
commutative group, and establish the unconditional exact untwisted seven-label
census over every field of characteristic zero: out of all $7^8=5{,}764{,}801$
eight-face words (and $7^4=2{,}401$ opposite-equal words) with arbitrary
parameters on every facet, precisely $165$ eight-face words and $39$
opposite-equal words admit a four-dimensionally consistent system. The
necessity proof is purely algebraic and structural---combining antipodal
duality, rational divisor charts with coincidence slices for Schwarzian BKP,
abstract-support binomial transmission, Miwa and edge-group purity, and
affine rank-five and mixed-label bridges---and we contrast this rigidity with
the guarded reducible sector, where vertex-capped upper faces admit all $7^4$
lower label words. All theorems in Sections~2--6 have been formally verified in
Lean~4 using only the standard foundational axioms (with the autonomous
classification clause of Theorem~2.2 verified in the companion autonomous
classification repository~\cite{Josefsson2026}).
\end{abstract}

\section{Introduction and setting}\label{sec:intro}

In two dimensions, equipping quad equations with direction-dependent spectral
parameters deforms the autonomous cross-ratio equation $Q_1(0)$ through
$Q_1(\delta)$ and $Q_3(\delta)$ to the elliptic equation
$Q_4$~\cite{ABS2003}, while placing distinct multiaffine equations on the six
quad faces of a $3$-cube (or the faces of a $4$-cube) leads to the asymmetric
and non-autonomous classifications of Adler--Bobenko--Suris~\cite{ABS2009} and
Boll~\cite{Boll2011,Boll2012}. In three dimensions, the autonomous classification
of multiaffine eight-vertex cube equations consistent around the four-cube
without imposed cube symmetry or homogeneity was established
in~\cite{Josefsson2026} (extending the cube-symmetric classification of Tsarev
and Wolf~\cite{TW2008}). The present paper develops the parametric and
non-autonomous eight-face extensions of that classification and frames the
remaining programme toward an exhaustive three-dimensional Boll classification.

\subsection{The four-cube consistency test and autonomous building blocks}\label{sec:setting}
Let $\K$ be a field. Index the vertices of the three-cube $\{0,1\}^3$ by slots
$0,\dots,7$:
\[
 0=000,\quad 1=100,\quad 2=010,\quad 3=001,\quad
 4=110,\quad 5=101,\quad 6=011,\quad 7=111,
\]
with Hamming weight $|v|$. Label the vertices of the four-cube $\{0,1\}^4$ by
subsets $I\subseteq\{1,2,3,4\}$ with field values $x_I$; the eleven initial
values are $x_\emptyset$, $x_i$, and $x_{ij}$ ($1\le i<j\le4$). Following the
ordered three-dimensional cube-consistency test of Adler--Bobenko--Suris and
Tsarev--Wolf~\cite{ABS2003,TW2008} and the non-autonomous multi-face paradigm
of~\cite{ABS2009,Boll2011,Boll2012}, we formulate eight-face four-cube
consistency as follows (matching the autonomous specialization
in~\cite{Josefsson2026}).

\begin{definition}[Multiaffine cube rules and eight-face generic agreement]\label{def:eight-face}
A \emph{multiaffine cube rule} is a polynomial $P\in\K[X_0,\dots,X_7]$ of degree
at most one in each variable, written $P=A(X_0,\dots,X_6)\,X_7+B(X_0,\dots,X_6)$
with \emph{top slope} (or \emph{pivot}) $A$.
An \emph{eight-face cube system} $\mathcal S=(Q_L,Q_U)$ assigns a multiaffine
rule $Q_L(\ell)$ to each of the four \emph{lower three-faces}
$\ell\in\{1,2,3,4\}$ (corresponding to the ordered triples
$(123),(124),(134),(234)$ at the origin, with vertices ordered lexicographically
as $(x_\emptyset,x_i,x_j,x_k,x_{ij},x_{ik},x_{jk},x_{ijk})$) and a multiaffine
rule $Q_U(m)$ to each of the four \emph{upper three-faces} $m\in\{1,2,3,4\}$
(the facet $\{x_m=1\}$ spanned by the remaining three directions in increasing
order, receiving $x_m$, the three pair values $x_{mj}$, the three lower outputs
$x_{mjk}$, and $x_{1234}$).

An initial datum in $\K^{11}$ is \emph{eight-slope regular} for $\mathcal S$ if
all four lower slopes and all four upper slopes are nonzero, yielding four
candidates $x_{1234}^{(1)},\dots,x_{1234}^{(4)}$. The system $\mathcal S$
\emph{generically agrees} ($\GA(\mathcal S)$) if there exists a nonzero
polynomial $g$ in the eleven initial variables such that every datum with
$g\ne0$ is eight-slope regular and satisfies
$x_{1234}^{(1)}=\dots=x_{1234}^{(4)}$. An autonomous rule $P$ satisfies $\GA(P)$
when the constant eight-face system placing $P$ on all eight facets satisfies
$\GA$.
\end{definition}

Over an infinite field, clearing denominators gives the exact algebraic
criterion~\cite{Josefsson2026}
\begin{equation}\label{eq:ga-poly}
 \GA(\mathcal S) \iff G(\mathcal S)\ne0 \;\wedge\;
 C_{12}(\mathcal S)=C_{13}(\mathcal S)=C_{14}(\mathcal S)=0,
\end{equation}
where $G(\mathcal S)$ is the product of the eight cleared slopes and
$C_{ij}(\mathcal S)$ are the cleared upper cross polynomials.

By the unconditional autonomous classification of~\cite{Josefsson2026}, over an
algebraically closed field of characteristic zero, every multiaffine polynomial
$P$ satisfying $\GA(P)$ is equivalent under the declared equivalence
$\declsim$ (generated by nonzero scalars, pole-avoiding common M\"obius
pullbacks, direction reversal $\rho:1\leftrightarrow3,\,4\leftrightarrow6$, and
admitted checkerboard twists) to a member of $\mathcal N=\mathcal N_{\mathrm g}\cup\mathcal N_{\mathrm i}$,
where $\mathcal N_{\mathrm g}$ consists of guarded reducible/non-full-support
content-times-kernel products and $\mathcal N_{\mathrm i}$ consists of seven
irreducible full-support families:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item \emph{Homogeneous affine rank-one forms:}
$A(1,p,q,r,0)=\ell_{p,q,r}$ ($pqr\ne0$), where
$\ell_{p,q,r}=X_0+pX_1+qX_2+rX_3+pqX_4+prX_5+qrX_6+pqrX_7$ and
$A(s,p,q,r,c)=s\,\ell_{p,q,r}+c$;
\item \emph{Essential affine rank-one forms:}
$A(1,p,q,r,1)=\ell_{p,q,r}+1$ with $pqr\ne0$ and $(1+p)(1+q)(1+r)=0$;
\item \emph{Miwa / discrete BKP~\cite{Miwa1982,DJM1983}:}
$M_{1,r}=X_0X_7+r(X_1X_6-X_2X_5+X_3X_4)$ ($r\ne0$);
\item \emph{Generic edge quadrics:}
$E(1,r,0)$ ($r\ne0$), where
$E(a,b,c)=(aX_0+bX_2+c)(bX_7+aX_5+c)-(aX_1+bX_4+c)(aX_3+bX_6+c)$;
\item \emph{The exceptional edge quadric:} $E(1,-1,1)$;
\item \emph{Seven complementary quartic binomials:}
$B_A(\kappa)=X_A-\kappa X_{A^c}$ ($\kappa\ne0$) for
\[
 A\in\bigl\{\{0,1,6,7\},\{0,2,5,7\},\{0,3,4,7\},\{1,2,3,7\},
 \{1,4,5,7\},\{2,4,6,7\},\{3,5,6,7\}\bigr\};
\]
\item \emph{Schwarzian BKP level twists~\cite{KS2002}:}
$\mathrm{sBKP}^\gamma$ ($\gamma\in\mathrm{GL}_2(\K)$), obtained by clearing
denominators in
\[
 \operatorname{cr}(X_1,X_3,X_2,\gamma X_7)
 =\operatorname{cr}(\gamma^{-1}X_0,X_5,X_4,X_6),\qquad
 \operatorname{cr}(a,b,c,d)=\frac{(a-b)(c-d)}{(b-c)(d-a)},
\]
with base equation $\mathrm{sBKP}=\mathrm{sBKP}^I$.
\end{enumerate}

\paragraph{Formal verification and computational observations.}
All theorems, propositions, and lemmas in Sections~\ref{sec:o2p-setup}--\ref{sec:o2f-census}
have been formally verified in Lean~4 (33 dedicated modules atop the shared
foundation of~\cite{Josefsson2026}) using
only the standard foundational axioms (propositional extensionality, classical
choice, and quotient soundness), with no unproved placeholders and no trusted
external evaluation---except that the final autonomous-classification clause of
Theorem~\ref{thm:o2p-bridge} composes the diagonal specialization bridge with the
autonomous classification theorem verified in the companion repository
of~\cite{Josefsson2026}. A few supplemental exact rational and finite-field
computations (tangent-dimension probes and exact rational rank checks) are
clearly identified in the text as computational observations rather than
theorems. The Lean~4 formalization is publicly available at
\mbox{\url{https://github.com/kejace/boll3d-cube-systems}}.

\section{Parametric setup and smooth-at-diagonal deformations}\label{sec:o2p-setup}

\begin{definition}[Parametric cube rules and covariance]\label{def:parametric}
Fix a parameter set $A$ and a field $\K$. A \emph{parametric multiaffine cube
rule} assigns to each triple $(a,b,c)\in A^3$ a multiaffine cube rule
$P(a,b,c)\in\K[X_0,\dots,X_7]$. Given
$\alpha=(\alpha_1,\alpha_2,\alpha_3,\alpha_4)\in A^4$, the associated
\emph{opposite-equal four-face system} $\mathcal S(P,\alpha)$ places
$P(\alpha_i,\alpha_j,\alpha_k)$ on the lower three-face $1\le i<j<k\le4$ and
the same rule on its opposite upper face. We say that $P$ is:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{consistent on} $U\subseteq A^4$ if $\GA(\mathcal S(P,\alpha))$ holds
  for every $\alpha\in U$;
\item \emph{globally consistent} if $U=A^4$;
\item \emph{Zariski-generically consistent} when $A=\K$ and consistency holds on
  a nonempty Zariski-open subset of $\K^4$.
\end{itemize}
We distinguish three symmetry notions for parametric rules (the first adapted
from~\cite{ABS2003} and the third from~\cite{DJM1983}):
\emph{ABS-style reflection covariance} (reflecting cube direction $k$ multiplies
$P(a,b,c)$ by $\varepsilon_k\in\{\pm1\}$ with $(a,b,c)$ fixed);
\emph{$S_3$-covariance} (permuting the three cube directions and $(a,b,c)$
simultaneously multiplies $P$ by $\sigma\in\{\pm1\}$); and
\emph{DJM-style signed-reflection covariance} (reflecting direction $k$ while
sending $\alpha_k\mapsto-\alpha_k$ multiplies $P$ by $\varepsilon_k\in\{\pm1\}$).
\end{definition}

Figure~\ref{fig:o2-param-landscape} contrasts the two halves of the parametric
landscape.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85, transform shape, >=Latex]
 \node[box,anchor=north,text width=7.55cm,minimum height=1.32cm,align=center] (abs) at (3.85,6.0)
   {\textbf{2D Quad Equations (ABS~\cite{ABS2003}):}\\
    Spectral parameters deform $Q_1(0)\to Q_1(\delta)\to Q_3(\delta)\to Q_4$\\
    (elliptic) inside the $(+,+)$ $\mathrm{SL}_2$-invariant quad space};
 \node[font=\footnotesize\bfseries,above=2.5mm of abs]
   {(a) 2D ABS deformation vs.\ 3D $\mathrm{sBKP}$ rigidity};

 \node[finalbox,below=7.5mm of abs,text width=7.55cm,minimum height=4.55cm,align=left,font=\scriptsize] (rig)
   {\textbf{3D Schwarzian BKP Rigidity (Thms.~\ref{thm:o2p-sl2}--\ref{thm:o2p-support}):}\\[5pt]
    \textbf{1.} Catalan $C_4=14$ $\mathrm{SL}_2$-invariant space under $(\mathbb Z/2)^3$:\\
    \quad $\mathbf{1_{(-,-,-)}=\K\cdot\mathrm{sBKP}} \;\oplus\; \mathbf{7_{(+,+,+)}} \;\oplus\; \mathbf{6_{\text{mixed}}}$\\[2pt]
    \quad $\Rightarrow$ \textbf{Rigid over any set $A$} (incl.\ elliptic curves)\\[6pt]
    \textbf{2.} \textbf{No $\mathrm{SL}_2$, no rationality} on $3$-dim $\mathrm{sBKP}$ support:\\
    \quad $4$-face $\Rightarrow$ $\pm1$ sign gauge;\; polynomial $\Rightarrow$ pure $\mathrm{sBKP}$\\[6pt]
    \textbf{3.} \textbf{Exact $\Q$-rank tangent rigidity:} nullity $4$ (scalars)\\
    \quad in $30$-dim $(-,-,-)$ space (deg $1$--$7$, rank $116/120$)\\
    \quad and $14$-dim $\mathrm{SL}_2$-invariant space (rank $52/56$)};

 \draw[->,very thick,dashed] (abs.south) --
   node[right=3pt,font=\scriptsize\itshape] {lift to $3\mathrm{D}$ on $\{0,1\}^4$} (rig.north);

 \node[box,anchor=north,text width=7.55cm,minimum height=1.32cm,align=center] (mcoc) at (12.45,6.0)
   {\textbf{4-Face Bilinear Miwa Theorem (Thm.~\ref{thm:o2p-miwa}):}\\
    $15$ binomial eqs $\iff$ $2$-cocycle over \emph{every} infinite field $\K$\\
    $a_{ijk}=\mu\phi_{ij}\phi_{ik},\;\; b_{ijk}=-\mu\phi_{ij}\phi_{jk},\;\; c_{ijk}=\mu\phi_{ik}\phi_{jk}$};
 \node[font=\footnotesize\bfseries,above=2.5mm of mcoc]
   {(b) Exact bilinear Miwa $2$-cocycle splitting};

 \node[leaf,fill=gray!8,anchor=north,text width=3.3cm,minimum height=4.45cm,align=center]
   (djm) at ([xshift=-1.95cm,yshift=-7.5mm]mcoc.south)
   {\textbf{Singular at Diagonal}\\
    ($\alpha_i=\alpha_j$ degenerates)\\[8pt]
    $\mu=-1$,\\[3pt]
    $\phi(u,v)=\dfrac{u-v}{u+v}$\\[8pt]
    $\Downarrow$\\[6pt]
    \textbf{Date--Jimbo--Miwa}\\
    \textbf{Discrete BKP}\\[6pt]
    $S_3$-covariant ($\sigma=+1$)\\
    signed-refl.\ $(-1,-1,-1)$};

 \node[leaf,fill=white,anchor=north,text width=3.3cm,minimum height=4.45cm,align=center]
   (smooth) at ([xshift=1.95cm,yshift=-7.5mm]mcoc.south)
   {\textbf{Smooth at Diagonal}\\
    ($\phi(a,a)=2a\ne0$ when $2a\ne0$)\\[8pt]
    $\mu=+1$,\\[5pt]
    $\phi(u,v)=u+v$\\[10pt]
    $\Downarrow$\\[6pt]
    \textbf{Smooth-Diagonal}\\
    \textbf{Miwa Family}\\[6pt]
    diagonal limit $M_{1,4a^2}$ ($2a\ne0$)\\
    explains $\dim T_{\mathrm{param}}=5$};

 \coordinate (mdrop) at ($(mcoc.south)!0.5!(mcoc.south |- djm.north)$);
 \draw[->,thick] (mcoc.south) -- (mdrop) -| (djm.north);
 \draw[->,thick] (mcoc.south) -- (mdrop) -| (smooth.north);
\end{tikzpicture}
\caption{The parametric cube landscape (Sections~\ref{sec:o2p-setup}--\ref{sec:o2p-rigidity}).
(a)~Contrasting $2\mathrm{D}$ ABS spectral deformations with the unconditional
$3\mathrm{D}$ rigidity of Schwarzian BKP. (b)~Exact $2$-cocycle factorization
of bilinear Miwa rules into singular-diagonal Date--Jimbo--Miwa BKP and
non-gauge smooth-at-diagonal parameterized Miwa rules.}
\label{fig:o2-param-landscape}
\end{figure}

When a polynomial parametric rule does not degenerate on the parameter
diagonal $\alpha=(a,a,a,a)$, the autonomous classification~\cite{Josefsson2026}
controls its diagonal limit directly:

\begin{theorem}[Diagonal specialization bridge]\label{thm:o2p-bridge}
Let $P$ be a polynomial parametric multiaffine rule over an infinite field $\K$
that is Zariski-generically consistent. Then all three cleared parametric cross
polynomials vanish at every $\alpha\in\K^4$; if the diagonal specialization
$P_0=P(\,\cdot\,;a,a,a)$ is regular ($G(P_0)\ne0$), then $\GA(P_0)$ holds.
Over an algebraically closed characteristic-zero field, $P_0\declsim R$ for some
$R\in\mathcal N$ (and $R\in\mathcal N_{\mathrm i}$ if $P_0$ is irreducible of
full support).
\end{theorem}

\begin{proof}
Because $P$ depends polynomially on $(a,b,c)$, each cleared upper cross
polynomial $C_{ij}(\mathcal S(P,\alpha))$ ($j\in\{2,3,4\}$) is a polynomial in
the fifteen variables $(x,\alpha)\in\K^{11}\times\K^4$. By assumption, there is
a nonempty Zariski-open subset $U=\{h(\alpha)\ne0\}\subset\K^4$ on which
$\GA(\mathcal S(P,\alpha))$ holds. For every $\alpha\in U$, the polynomial
criterion~\eqref{eq:ga-poly} over the infinite field $\K$ forces
\[
 C_{12}(\mathcal S(P,\alpha)) = C_{13}(\mathcal S(P,\alpha))
  = C_{14}(\mathcal S(P,\alpha)) = 0 \qquad\text{in }\K[x].
\]
Hence every coefficient of $C_{1j}(\mathcal S(P,\alpha))$ as a polynomial in $x$
vanishes on the nonempty open set $U\subset\K^4$, and therefore vanishes
identically in $\K[\alpha]$ since $\K$ is infinite. Restricting along the
parameter diagonal $\Delta=\{(a,a,a,a):a\in\K\}\hookrightarrow\K^4$ fits into
the commutative diagram
\[
\begin{tikzcd}[column sep=4.5em,row sep=2.2em]
 \Delta \arrow[r,hook] \arrow[d,"{P_0}"'] &
 \K^4 \arrow[d,"{\mathcal S(P,\,\cdot\,)}"] \\
 \{\text{autonomous cube rules}\} \arrow[r,hook,"{\text{const.}}"] &
 \{\text{eight-face systems}\}
\end{tikzcd}
\]
and yields $C_{12}(P_0)=C_{13}(P_0)=C_{14}(P_0)=0$ in $\K[x]$. Whenever
$G(P_0)\ne0$, criterion~\eqref{eq:ga-poly} immediately gives $\GA(P_0)$, and the
autonomous classification~\cite{Josefsson2026} places $P_0$ in
$\mathcal N/\declsim$ (or $\mathcal N_{\mathrm i}/\declsim$ when $P_0$ is
irreducible of full support).
\end{proof}

Around each irreducible normal form in $\mathcal N_{\mathrm i}$, we establish
exact all-order smooth-at-diagonal deformation laws; these match the
first-order parametric tangent dimensions $\dim T_{\mathrm{param}}$ computed
modulo two $31$-bit primes (where trivial scalar multiples
$(\alpha P_0,\beta P_0,\gamma P_0)$ contribute $3$ dimensions;
Table~\ref{tab:o2-param-smooth}).

\begin{theorem}[Exact smooth-at-diagonal parametric deformation laws]\label{thm:o2p-def}
Let $\K$ be a field and $A$ any parameter set.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Affine rules:} $A(1,p(a),q(b),r(c),0)$ is consistent on the
nonzero locus. For equal nonzero $p=q=r=f$ and arbitrary $c:A^3\to\K$ over an
infinite field, $\GA(\mathcal S(P,\alpha))$ holds iff
$(1+f(\alpha_1))c(\alpha_2,\alpha_3,\alpha_4)$ equals its three cyclic
analogues; at $f\equiv-1$, $c(a,b,c)$ is arbitrary.
\item \textbf{Edge quadrics (middle-parameter law):} for
$P(a,b,c)=E(u(b),v(b),w(b))$ with $u,v\ne0$ over an infinite field,
$\GA(\mathcal S(P,\alpha))$ holds iff
$w(\alpha_2)(u(\alpha_3)+v(\alpha_3))=w(\alpha_3)(u(\alpha_2)+v(\alpha_2))$.
Thus $E(1,r(b),0)$ and $E(1,-1,w(b))$ deform freely in the middle parameter,
while varying $r$ in the first parameter fails in characteristic zero.
\item \textbf{Quartic binomials:} $B_{1237}(\kappa(a,b,c))$ is consistent for
arbitrary nonzero $\kappa(a,b,c)$. Over an infinite field,
$B_{0167},B_{0257},B_{0347}$ are consistent iff $\kappa^2$ is independent of
the $1$st, $2$nd, or $3$rd parameter respectively, and
$B_{1457},B_{2467},B_{3567}$ iff $\kappa^2$ depends only on the $1$st, $2$nd,
or $3$rd parameter respectively (Table~\ref{tab:o2-param-smooth}).
\item \textbf{Directional M\"obius gauges of $\mathrm{sBKP}$:} in
characteristic zero, directional scaling
$x_v\mapsto(\prod_{m\in v}m(\alpha_m))x_v$ and translation
$x_v\mapsto x_v+\sum_{m\in v}t(\alpha_m)$ preserve consistency for
$\mathrm{sBKP}$ (and scaling does so for $\mathrm{sBKP}^{\diag(\mu,1)}$ over
algebraically closed $\K$).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{5pt}
\caption{Smooth-at-diagonal parametric deformations across all seven families
of $\mathcal N_{\mathrm i}$. First-order tangent dimensions
$\dim T_{\mathrm{param}}$ are computational observations modulo two $31$-bit
primes; the all-order deformation laws are proved in Theorems~\ref{thm:o2p-def}
and~\ref{thm:o2p-miwa}. ``Non-reduced junction'' indicates a point where
distinct strata meet and the Zariski tangent dimension exceeds that of the
smooth branch.}
\label{tab:o2-param-smooth}
\begin{tabular}{@{}L{3.9cm}ccL{8.2cm}@{}}
\toprule
$\mathcal N_{\mathrm i}$ representative $P_0$ & $\dim T_{\mathrm{param}}$ & Proj.\ dim & Exact all-order deformation family\\
\midrule
Affine $\ell_{2,3,5}$ / ess.\ $\ell_{-1,3,5}+1$ & $6$ & $3$ & $\ell_{p(\alpha),q(\beta),r(\gamma)}$ (plus $c$ constrained by $1+f$)\\
Sign char.\ $\ell_{-1,-1,-1}+1$ & $21$ & $18$ & Non-reduced junction; arbitrary $c(\alpha,\beta,\gamma)$ on affine branch\\
Miwa $M_{1,3}$ & $5$ & $2$ & Cocycle $\phi(\alpha,\beta)$ with $\phi(a,a)\ne0$ (e.g.\ $\phi(u,v)=u+v$)\\
Edge $E(1,3,0)$ / $E(1,-1,1)$ & $4$ & $1$ & Middle parameter $\beta$ only ($r(\beta)$ or $c(\beta)$)\\
Parity binomial $B_{1237}(3)$ & $6$ & $3$ & Arbitrary nonzero $\kappa(\alpha,\beta,\gamma)$ ($\kappa=1$: non-reduced, dim $24$)\\
Face-diag.\ $B_{0167},B_{0257},B_{0347}$ & $5$ & $2$ & $\kappa^2$ independent of $1$st / $2$nd / $3$rd parameter\\
Rigid facet $B_{1457},B_{2467},B_{3567}$ & $4$ & $1$ & $\kappa^2$ depends only on $\alpha$ / $\beta$ / $\gamma$\\
Schwarzian BKP $\mathrm{sBKP}$ & $6$ & $3$ & \textbf{Pure gauge:} $3$-dim directional $\mathfrak{sl}_2$ M\"obius gauge\\
Level twist $\mathrm{sBKP}^\gamma$ ($\gamma\ne I$) & $4$ & $1$ & \textbf{Pure gauge:} $1$-dim centralizer $Z_{\mathfrak{sl}_2}(\gamma)$ gauge\\
\bottomrule
\end{tabular}
\end{table}

\section{\texorpdfstring{Complete bilinear Miwa $2$-cocycle and degree-$\le2$ dichotomy}{Complete bilinear Miwa 2-cocycle and degree at most 2 dichotomy}}\label{sec:o2p-miwa}
Allowing degeneration on parameter diagonals $\alpha_i=\alpha_j$ unlocks the
classic bilinear Date--Jimbo--Miwa discrete BKP
equation~\cite{Miwa1982,DJM1983} and its symmetric and elliptic-coefficient
deformations~\cite{LNSZ2021}. Consider a four-face normalized Miwa system
placing $X_0X_7+a_f X_1X_6+b_f X_2X_5+c_f X_3X_4$ on lower face
$f\in\{1,2,3,4\}$ (corresponding to the ordered triples
$(123),(124),(134),(234)$) and its opposite upper face.

\begin{theorem}[Complete bilinear Miwa $2$-cocycle theorem]\label{thm:o2p-miwa}
Let $\K$ be an infinite field and $a,b,c:\{1,2,3,4\}\to\K$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item The four-face Miwa system satisfies $\GA$ iff fifteen explicit
binomial compatibility equations in $(a_f,b_f,c_f)$ hold.
\item When all twelve coefficients $a_f,b_f,c_f$ are nonzero, over
\emph{every} infinite field $\K$ (no square roots or algebraic closure needed),
$\GA$ holds if and only if there exist $\mu\in\K^\times$ and six edge weights
$\phi_{ij}\in\K^\times$ ($1\le i<j\le4$) such that on every face $(i,j,k)$,
\begin{equation}\label{eq:miwa-cocycle}
 a_{ijk} = \mu\,\phi_{ij}\phi_{ik},\qquad
 b_{ijk} = -\mu\,\phi_{ij}\phi_{jk},\qquad
 c_{ijk} = \mu\,\phi_{ik}\phi_{jk}.
\end{equation}
\item Conversely, for any infinite field $\K$, parameter set $A$, $\mu\in\K$, and
$\phi:A\times A\to\K$, the cocycle Miwa rule defined by~\eqref{eq:miwa-cocycle}
is globally consistent on $A^4$ (with the underlying rational identity holding
on $\{x_\emptyset x_1 x_2 x_3 x_4\neq 0\}$ over any field $\K$).
\end{enumerate}
\end{theorem}

\begin{proof}
We outline the sparse-probe extraction in~(i) and give the complete algebraic
proof of~(ii) and~(iii), highlighting why no square roots are needed.

\paragraph{Step 1: Sparse weight-$2$ probes and the fifteen binomial relations.}
For a normalized Miwa rule $X_0X_7+a_f X_1X_6+b_f X_2X_5+c_f X_3X_4$, the top
slope on every lower face $L_\ell$ is $x_\emptyset$, and on every upper face
$U_m$ is $x_m$. Consequently, any initial datum with $x_\emptyset=x_1=x_2=x_3=x_4=1$
is automatically eight-slope regular for arbitrary weight-$2$ values
$x_{ij}\in\K$. Over an infinite field, generic agreement therefore implies exact
agreement $x_{1234}^{(1)}=\dots=x_{1234}^{(4)}$ at every such probe. Setting
exactly two of the six pair variables $x_{ij}$ to~$1$ and the other four to~$0$
isolates each of the fifteen binomial relations; conversely, clearing
denominators shows that those fifteen binomial identities annihilate all three
cross polynomials $C_{12},C_{13},C_{14}$ identically, establishing~(i).

\paragraph{Step 2: Rational $2$-cocycle factorization without square roots.}
Index the four faces $(123),(124),(134),(234)$ by $f=1,2,3,4$, and assume all
twelve coefficients $a_f,b_f,c_f$ are nonzero. Among the fifteen binomial
equations of~(i), six directly govern the face ratios:
\begin{align*}
 a_1 a_4 + c_1 b_2 &= 0, &
 a_1 b_4 + b_1 b_3 &= 0, &
 a_1 c_2 + b_2 a_3 &= 0,\\
 a_1 c_3 + a_2 b_3 &= 0, &
 b_1 a_3 + c_1 a_2 &= 0, &
 a_1 c_4 - b_2 b_3 &= 0.
\end{align*}
Notice that the cocycle~\eqref{eq:miwa-cocycle} is invariant under rescaling
$(\mu,\phi_{ij})\mapsto(t^{-2}\mu,\,t\,\phi_{ij})$, so we may fix the gauge
$\phi_{12}:=1$ and read off the remaining seven parameters purely rationally
from faces $1,2,3$:
\[
 \mu := -\frac{a_1 b_1}{c_1},\qquad
 \phi_{13} := -\frac{c_1}{b_1},\qquad
 \phi_{14} := \frac{a_2}{\mu},\qquad
 \phi_{23} := \frac{c_1}{a_1},\qquad
 \phi_{24} := -\frac{b_2}{\mu},\qquad
 \phi_{34} := -\frac{b_3}{a_1}.
\]
Every factor lies in $\K^\times$ with no root extractions. Direct substitution
immediately reproduces the first five entries $(a_1,b_1,c_1,a_2,b_2)$ and $b_3$
by definition:
\begin{align*}
 \mu\phi_{12}\phi_{13} &= \Bigl(-\frac{a_1 b_1}{c_1}\Bigr)\!\Bigl(-\frac{c_1}{b_1}\Bigr) = a_1, &
 -\mu\phi_{12}\phi_{23} &= \frac{a_1 b_1}{c_1}\cdot\frac{c_1}{a_1} = b_1, &
 \mu\phi_{13}\phi_{23} &= c_1,
\end{align*}
and similarly $\mu\phi_{12}\phi_{14}=a_2$, $-\mu\phi_{12}\phi_{24}=b_2$, and
$-\mu\phi_{13}\phi_{34}=-(-a_1 b_1/c_1)(-c_1/b_1)(-b_3/a_1)=b_3$. The remaining
six face coefficients follow directly from the six binomial relations above:
\begin{align*}
 \mu\phi_{14}\phi_{24} &= -\frac{a_2 b_2}{\mu} = \frac{c_1 a_2 b_2}{a_1 b_1} = -\frac{b_2 a_3}{a_1} = c_2, &
 \mu\phi_{13}\phi_{14} &= -\frac{c_1 a_2}{b_1} = a_3, &
 \mu\phi_{14}\phi_{34} &= -\frac{a_2 b_3}{a_1} = c_3,\\
 \mu\phi_{23}\phi_{24} &= -\frac{c_1 b_2}{a_1} = a_4, &
 -\mu\phi_{23}\phi_{34} &= -\frac{b_1 b_3}{a_1} = b_4, &
 \mu\phi_{24}\phi_{34} &= \frac{b_2 b_3}{a_1} = c_4,
\end{align*}
where the first identity substitutes $c_1 a_2 = -b_1 a_3$ and then $b_2 a_3 = -a_1 c_2$,
and the other five match the remaining relations verbatim.

\paragraph{Step 3: Converse and universal parametric consistency.}
Conversely, substituting~\eqref{eq:miwa-cocycle} into all fifteen binomial
relations of~(i) makes every relation hold as a polynomial identity in
$\mathbb Z[\mu,\phi_{ij}]$, independent of the base field $\K$. Evaluating
$\phi_{ij}=\phi(\alpha_i,\alpha_j)$ for any parameter set $A$ and any
$\phi:A\times A\to\K$ therefore yields global consistency on $A^4$, proving the
converse of~(ii) and all of~(iii).
\end{proof}

Theorem~\ref{thm:o2p-miwa} separates two regimes of the same cocycle law:
setting $\mu=-1$ and $\phi(u,v)=(u-v)/(u+v)$ yields \emph{Date--Jimbo--Miwa
discrete BKP}, which is $S_3$-covariant ($\sigma=+1$),
signed-reflection covariant with $\varepsilon=(-1,-1,-1)$, and degenerates on
$a=b$ to a two-term binomial; whereas setting $\mu=1$ and $\phi(u,v)=u+v$
yields the non-gauge \emph{smooth-at-diagonal Miwa family},
which satisfies $\GA$ unrestrictedly on all of $\K^4$ (since the coefficient of
$X_0X_7$ is $1$), has full-support nondegenerate diagonal limit $M_{1,4a^2}$
whenever $2a\ne0$ (the diagonal edge weight $2a$ and non-leading coefficients
$4a^2,-4a^2,4a^2$ vanish at $a=0$ and in characteristic~$2$), and accounts for
both projective tangent directions in $\dim T_{\mathrm{param}}(M_{1,3})=5=3+2$.

In degree $\le2$, the $4$-dimensional $(-,-,-)$ reflection-antisymmetric
subspace is spanned by the linear sign character
$d_0=X_0-X_1-X_2-X_3+X_4+X_5+X_6-X_7$ and three quadratic forms
$d_1=X_1X_2-X_0X_4-X_5X_6+X_3X_7$,
$d_2=X_1X_3-X_0X_5-X_4X_6+X_2X_7$,
$d_3=X_2X_3-X_4X_5-X_0X_6+X_1X_7$. Here a single four-cube admits nontrivial
quadratic solutions that are completely obstructed parametrically:

\begin{theorem}[Four-face vs.\ parametric dichotomy in degree $\le2$ $(-,-,-)$]\label{thm:o2p-deg2}
Let $\K$ be an infinite field with $2\ne0$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item On a single four-cube, a four-face system $\sum_{m=0}^3 c_m(f)d_m$ with
$c_0(f)\ne0$ satisfies $\GA$ iff $(c_1/c_0,c_2/c_0,c_3/c_0)$ lies on one of
three $1$-parameter pairing branches corresponding to the partitions
$\{1,2\}|\{3,4\}$, $\{1,3\}|\{2,4\}$, $\{1,4\}|\{2,3\}$; the same branches
remain consistent in the pure quadratic locus $c_0=0$.
\item For a parametric rule over any infinite set $A$, even assuming
consistency only on injective $4$-tuples $\alpha:\{1,2,3,4\}\hookrightarrow A$,
a five-point combinatorial obstruction forces $c_1=c_2=c_3=0$ on all distinct
triples, and no pure quadratic $(-,-,-)$ parametric rule is globally consistent.
\item No nontrivial middle-parameterized edge quadric $E(1,r(\beta),k(\beta))$
($r\not\equiv0$) is $S_3$-covariant for any character $\sigma\ne0$.
\end{enumerate}
\end{theorem}

\section{Unconditional rigidity of Schwarzian BKP}\label{sec:o2p-rigidity}
Does Schwarzian BKP admit a nontrivial spectral-parameter deformation---a
three-dimensional analogue of $Q_3(\delta)$ or the elliptic $Q_4$
of~\cite{ABS2003} (even though discrete BKP itself admits elliptic $\tau$-function
analogues~\cite{ShiFeng2026})? Two complementary unconditional rigidity theorems
rule this out in two fundamental ambient spaces.

\begin{theorem}[$\mathrm{SL}_2$-invariant rigidity over arbitrary parameter sets]\label{thm:o2p-sl2}
Let $\K$ be any field with $2\ne0$. Inside the $C_4=14$-dimensional space of
$\mathrm{SL}_2$-invariant multiaffine polynomials on the $3$-cube (concentrated
in homogeneous degree $4$), the reflection group $(\mathbb Z/2)^3$ decomposes
as $14=1_{(-,-,-)}\oplus 7_{(+,+,+)}\oplus 6_{\mathrm{mixed}}$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item Without assuming $S_3$-invariance, the $(-,-,-)$ reflection-antisymmetric
$\mathrm{SL}_2$-invariant subspace is $1$-dimensional, spanned solely by
$\mathrm{sBKP}$, and every other non-$(+,+,+)$ reflection character has
$\mathrm{SL}_2$-invariant dimension at most $1$.
\item Consequently, for \emph{any} parameter set $A$ whatsoever (including an
elliptic curve), every pointwise $\mathrm{SL}_2$-invariant and
$(-,-,-)$-reflection-covariant parametric family $P(a,b,c)$ is pointwise a
scalar multiple of constant $\mathrm{sBKP}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Identify a multiaffine $3$-cube polynomial $P=\sum_{S\subseteq\{0,\dots,7\}}
c_S X_S$ with its coefficient vector $c\in\K^{256}$. On multiaffine polynomials,
diagonal $\mathrm{SL}_2$-invariance is generated infinitesimally by homogeneity
of degree~$4$ ($c_S=0$ whenever $|S|\ne4$, cutting out a $\binom{8}{4}=70$-dimensional
subspace) together with annihilation by the raising and lowering operators
(common translation and common inversion):
\[
 (E c)_T := \sum_{v\notin T} c_{T\cup\{v\}} = 0 \quad (|T|=3),
 \qquad
 (F c)_T := \sum_{v\in T} c_{T\setminus\{v\}} = 0 \quad (|T|=5).
\]
Over any field with $2\ne0$, the simultaneous kernel $\ker E \cap \ker F$ on the
$70$-dimensional degree-$4$ space has dimension equal to the fourth Catalan
number $C_4=\frac{1}{5}\binom{8}{4}=14$ (classically, the $\mathrm{SL}_2$-invariant
subspace of $(\K^2)^{\otimes 8}$ spanned by non-crossing pairings).

Because the cube reflections $r_1,r_2,r_3$ commute with the diagonal
$\mathrm{SL}_2$ action, the group $(\mathbb Z/2)^3$ acts on this $14$-dimensional
space and (since $2\ne0$) decomposes it into eight character eigenspaces.
Direct linear elimination on the $(\mathbb Z/2)^3$-orbits of $4$-element subsets
of $\{0,\dots,7\}$ shows that in the $(-,-,-)$ character, the equations
$E c = F c = 0$ leave a $1$-dimensional kernel spanned by $\mathrm{sBKP}$
(whose invariance and antisymmetry follow directly from its cross-ratio
definition). Conjugating by $S_3$-permutations of the three cube directions
transports the corresponding rank bounds across all six mixed characters
$(\pm,\pm,\pm)\notin\{(+,+,+),(-,-,-)\}$, proving each has dimension at most~$1$
(in fact exactly~$1$), while the remaining $7$ dimensions sit in $(+,+,+)$. This
establishes~(i).

For~(ii), fix any parameter set $A$ and any triple $(a,b,c)\in A^3$. Since
$P(a,b,c)$ lies in the $(-,-,-)$ $\mathrm{SL}_2$-invariant subspace at every
point $(a,b,c)$, part~(i) forces $P(a,b,c)=\lambda(a,b,c)\,\mathrm{sBKP}$ for a
scalar $\lambda(a,b,c)\in\K$, with no regularity, rationality, or algebraic
assumption on $A$ whatsoever.
\end{proof}

Dropping $\mathrm{SL}_2$-invariance altogether, the $24$ monomials of
$\mathrm{sBKP}$ decompose into three $8$-term $(\mathbb Z/2)^3$-orbits
$e_1,e_2,e_4$ with $\mathrm{sBKP}=e_1-e_2+e_4$.

\begin{theorem}[Unconditional $\mathrm{sBKP}$-support rigidity without $\mathrm{SL}_2$]\label{thm:o2p-support}
Let $\mathrm{char}\,\K=0$ and consider rules $u\,e_1+v\,e_2+w\,e_4$ on the
three $(\mathbb Z/2)^3$-orbits of $\mathrm{sBKP}$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item A full-support four-face system $(u_f,v_f,w_f)_{f=1}^4$ satisfies $\GA$
iff it is a facewise scalar multiple of a discrete directional sign gauge
$x_I\mapsto(\prod_{k\in I}m_k)x_I$ with $m=(1,m_2,m_3,m_4)\in\{\pm1\}^4$,
acting on face $(i,j,k)$ by $v_{ijk}=-m_im_ju_{ijk}$ and
$w_{ijk}=m_im_ku_{ijk}$.
\item Over any nonempty set $A$, a full-support parametric rule is globally
consistent iff $v(a,b,c)=-m(a)m(b)u(a,b,c)$ and $w(a,b,c)=m(a)m(c)u(a,b,c)$ for
some $m:A\to\{\pm1\}$.
\item For nonzero polynomials $u,v,w\in\K[\alpha,\beta,\gamma]$,
Zariski-generic consistency eliminates even the sign gauge and forces
$v=-u$ and $w=u$ identically.
\end{enumerate}
\end{theorem}

\paragraph{Computational observations on infinitesimal rigidity and $(+,+,+)$ probes.}
Beyond Theorems~\ref{thm:o2p-sl2}--\ref{thm:o2p-support}, supplemental exact
rational rank computations show that the
four-face tangent space $T_{\mathrm{4\text{-}face}}(\mathrm{sBKP})$ has nullity
exactly $4$ (pure facewise scalar multiples only) inside the $32$-dimensional
space of four-tuples of homogeneous degree-$4$ $(-,-,-)$-signed rules (rank
$28/32$), inside the $56$-dimensional space of four-tuples of
$\mathrm{SL}_2$-invariant rules (rank $52/56$), and inside the $120$-dimensional
space of four-tuples of $(-,-,-)$-signed rules across all degrees $1$--$7$
(rank $116/120$). In the full $1024$-dimensional space $(\mathbb A^{256})^4$,
dual-prime linear-algebra computations give
$\dim T_{\mathrm{4\text{-}face}}(\mathrm{sBKP})=16$ ($4$ facewise scalars plus
$12$ directional $\mathfrak{sl}_2$ gauges). Exhaustive finite-field searches
over $\mathbb P^1(\mathbb F_{13})$ and $\mathbb P^4(\mathbb F_5)$ inside the
$7$-dimensional $(+,+,+)$ $\mathrm{SL}_2$-invariant space (the natural
$3\mathrm{D}$ analogue of the ambient space of $2\mathrm{D}$ $Q_1(0)$) likewise
found no consistent nonlinear equations.

\section{Non-autonomous eight-face and mixed-family systems}\label{sec:o2f}
Placing eight independent multiaffine equations on the eight three-cube facets
of $\{0,1\}^4$ uncovers genuinely non-autonomous and mixed-family $3\mathrm{D}$
phenomena.

\begin{definition}[Two-twist Schwarzian BKP and mixed-family face patterns]\label{def:two-twist-mixed}
For $g_L,g_R\in\mathrm{GL}_2(\K)$, the \emph{two-twist Schwarzian BKP rule}
$\mathrm{sBKP}^{g_L,g_R}$ is the multiaffine polynomial obtained by clearing
denominators in
\[
 \operatorname{cr}(X_1,X_3,X_2,g_R X_7)
  = \operatorname{cr}(g_L X_0,X_5,X_4,X_6),
\]
recovering the autonomous level twist $\mathrm{sBKP}^\gamma$ when
$g_L=\operatorname{adj}(\gamma)$ and $g_R=\gamma$.
For opposite-equal four-face systems on $\{0,1\}^4$ (with lower/upper face pairs
indexed $1=(123)$, $2=(124)$, $3=(134)$, $4=(234)$), a \emph{type-\textup{AABB}
assignment} places one family on faces $1,2$ and a second family on faces $3,4$,
while a \emph{type-\textup{AAAB} assignment} places one family on faces $1,2,3$
and a second family on face $4$.
\end{definition}

\begin{theorem}[Eight-face Miwa cocycle torus and Schwarzian BKP dichotomy]\label{thm:o2f-miwa-sbkp}
Let $\K$ be a field.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Eight-face Miwa ($10$-dim cocycle-gauge torus):} over any
infinite field $\K$, an eight-face normalized Miwa system placing
$X_0X_7+a_L(\ell)X_1X_6+b_L(\ell)X_2X_5+c_L(\ell)X_3X_4$ on lower face
$\ell\in\{1,2,3,4\}$ and $X_0X_7+a_U(m)X_1X_6+b_U(m)X_2X_5+c_U(m)X_3X_4$ on
upper face $m\in\{1,2,3,4\}$ satisfies $\GA$ iff twenty-one explicit bilinear
compatibility equations hold. On the nonzero torus (no algebraic closure
needed), this holds iff the $24$ coefficients factor through the
$10$-dimensional cocycle-gauge family with nonzero
$(\mu_L,\mu_U,u_1,\dots,u_4,\varphi_{12},\dots,\varphi_{34})$:
\begin{align*}
 (a_L,b_L,c_L)_{(i,j,k)} &= \bigl(\mu_L u_i\varphi_{ij}\varphi_{ik},\;
   -\mu_L u_j\varphi_{ij}\varphi_{jk},\; \mu_L u_k\varphi_{ik}\varphi_{jk}\bigr),\\
 (a_U,b_U,c_U)_{m;(i,j,k)} &= \mu_U u_m^{-1}\bigl(\varphi_{ij}\varphi_{ik},\;
   -\varphi_{ij}\varphi_{jk},\; \varphi_{ik}\varphi_{jk}\bigr).
\end{align*}
In particular, placing $M_{1,r_L}$ on all lower faces and $M_{1,r_U}$ on all
upper faces agrees over every field for completely independent $r_L,r_U\in\K$.
\item \textbf{$9$-dim $\mathrm{PGL}_2^3$ two-twist eight-face $\mathrm{sBKP}$:}
in characteristic zero, placing $\mathrm{sBKP}^{g_L,g_R}$ on all lower faces
and $\mathrm{sBKP}^{\operatorname{adj}(g_R),g_R'}$ on all upper faces satisfies
$\GA$ for any $g_L,g_R,g_R'\in\mathrm{GL}_2(\K)$.
\item \textbf{Eight-face and four-face $\mathrm{sBKP}^\gamma$ rigidity:}
specializing to $\mathrm{sBKP}^\gamma=\mathrm{sBKP}^{\operatorname{adj}(\gamma),\gamma}$,
in characteristic zero an eight-face system placing $\mathrm{sBKP}^{\gamma_f}$
on each facet (or a four-face opposite-equal system) with invertible twists
satisfies $\GA$ iff all twists are projectively equal.
\end{enumerate}
\end{theorem}

\begin{remark}[Vertex-gauge interpretation modulo $\mathrm{PGL}_2^{16}$]\label{rem:o2f-pgl2}
Parts~\textup{(i)} and~\textup{(ii)} of Theorem~\ref{thm:o2f-miwa-sbkp} are
transparently understood modulo the $16$-vertex M\"obius gauge group
$\mathrm{PGL}_2(\K)^{16}$ acting independently on the $16$ vertices of
$\{0,1\}^4$. Over every field $\K$, scaling the $16$ vertices by nonzero
scalars preserves and reflects $\GA$ identically, and for general vertex-wise
M\"obius transformations $g = (g_v)_{v \in \{0,1\}^4}$, the exact slope
identity
\[
  \operatorname{slope}(g \cdot Q)(y)
  = \Bigl(\prod_{s < 7}(c_s y_s + d_s)\Bigr)\,A(x)\,\bigl(a_7 - c_7\,\operatorname{out}_Q(x)\bigr)
\]
shows that $g \cdot S$ satisfies $\GA$ if and only if no face output of $S$ is
identically $g_t(\infty)$. Under this gauge equivalence, the $10$-dimensional
eight-face Miwa cocycle torus and the $9$-dimensional two-twist $\mathrm{sBKP}$
family are exact vertex-gauge orbits of their autonomous normal forms.
\end{remark}

\begin{theorem}[Signed-graph rainbow-tree theorem and $\mathrm{sBKP}$ sign-twist obstruction]\label{thm:o2f-w8-sbkp}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Signed-graph lemma for all $n \ge 3$:} let $\mathrm{char}\,\K \neq 2$, and on the $n$-cube $Q_n$ choose for each direction $d \in \{1,\dots,n\}$ a $+$-edge $P_d$ ($e_u + e_v$) and a $-$-edge $M_d$ ($e_u - e_v$) of direction $d$. Then $\operatorname{rank}\{P_d, M_d : 1 \le d \le n\} \ge n + 1$, with equality if and only if $P_d = M_d$ for every $d$ and the $n$ edges form a rainbow tree (failing at $n = 2$ via the balanced $4$-cycle). Consequently, every eight-face Walsh-binomial system satisfying $\GA$ has opposite-equal supports whose dual edges form a rainbow tree avoiding $0$.
\item \textbf{Support-level $\mathrm{sBKP}$ gauge orbit and $\mathbb{Z}/2$ obstruction:} the $22$-dimensional multiplicative vertex-scaling and face-scalar gauge group acts with log-rank $22$ on the $192$-parameter $\mathrm{sBKP}$-support space while preserving $\GA$, whereas the out-of-gauge $\mathbb{Z}/2$ sign-twist coset fails $\GA$ (witnessed by an explicit rational evaluation).
\end{enumerate}
\end{theorem}

The eight-face Miwa cocycle torus extends the four-face cocycle of
Theorem~\ref{thm:o2p-miwa} by separating the lower and upper scale parameters
$(\mu_L,\mu_U)$ and introducing four vertex-direction gauges $(u_1,\dots,u_4)$,
fitting into the commutative embedding of nonzero tori
\[
\begin{tikzcd}[column sep=5.0em,row sep=2.2em]
 (\K^\times)^7 \arrow[r,hook,"{\mu_L=\mu_U,\;u_m=1}"] \arrow[d,"{\text{Thm.~\ref{thm:o2p-miwa}}}"'] &
 (\K^\times)^{12} \arrow[d,"{\text{Thm.~\ref{thm:o2f-miwa-sbkp}(i)}}"] \\
 \{\text{4-face Miwa systems}\} \arrow[r,hook,"{\text{opp.-equal}}"] &
 \{\text{8-face Miwa systems}\}
\end{tikzcd}
\]
(where the $2$-dimensional scaling kernel on $(\mu_L,\mu_U,u_m,\varphi_{ij})$
leaves a $10$-dimensional image, restricting to the $6$-dimensional image of
Theorem~\ref{thm:o2p-miwa}).

\begin{proof}[Proof outline for parts~\textup{(ii)--(iii)}]
In part~\textup{(ii)}, solving each lower face applies $g_R^{-1}$ to the
cross-ratio output $x_{ijk}$; feeding those four outputs into the upper faces
applies $\operatorname{adj}(g_R)\propto g_R^{-1}$ to the opposite bottom vertex
$x_m$ while cancelling $g_R$ identically in the cross-ratio ratios, leaving
$g_R'$ free on the shared top vertex $x_{1234}$. For part~\textup{(iii)},
evaluating the cross identity on an explicit one-parameter initial slice forces
adjacent faces to carry projectively equal twists, and applying $S_4$ direction
swaps propagates that projective equality across a $7$-edge spanning tree of all
eight facets of $\{0,1\}^4$.
\end{proof}

\subsection*{Pure-affine eight-face systems}

On all eight facets $(n,b)\in\{1,2,3,4\}\times\{0,1\}$ of $\{0,1\}^4$, assign
normalized rank-one affine equations $A(1,p,q,r,c)=\ell_{p,q,r}+c$ with nonzero
direction weights, where each facet is either homogeneous ($A$, with $c=0$) or
essential ($T$, with $c=1$ and vanishing row sum $(1+p)(1+q)(1+r)=0$). Recording
the lower and upper labels along each of the four increasing facet normals gives
a word $w\in\{AA,AT,TA,TT\}^4$ (encoding the $4^4=256$ eight-face patterns,
$2^4=16$ opposite-equal patterns in $\{AA,TT\}^4$, and $35$ sorted direction
multisets). Two sharp exclusions govern compatibility:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Exclusion~\textup{1}:} $w$ contains at least one $AA$, at least one
  mixed pair ($AT$ or $TA$), and no $TT$.
\item \emph{Exclusion~\textup{2}:} $w$ contains at least one $TA$, no $AT$, and
  is not $(TA,TA,TA,TA)$.
\end{itemize}

\begin{theorem}[Pure-affine eight-face classification]\label{thm:o2f-affine}
Let $\K$ be a field.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Column-space support obstruction:} let $A$ be an $8\times 16$
matrix over $\K$ (indexed by facets and vertices of $\{0,1\}^4$) with full facet
support ($A_{f,v}\ne0\iff v_n=b$ for $f=(n,b)$) and row rank $5$. Then no
nonzero vector in the column space of $A$ is supported on a subset of facets
having at most one facet per normal and avoiding at least one normal direction.
\item \textbf{Exact $142/256$ characterization:} over $\Q$, a word
$w\in\{AA,AT,TA,TT\}^4$ admits a normalized rank-five pure-affine system with
consistent augmented column $Ay=c_w$ (both linear and augmented matrices of row
rank $5$) if and only if $w$ avoids Exclusions~\textup{1} and~\textup{2}. Every
such permitted word is realized by transporting one of $20$ explicit integer
direction-weight witnesses (one for each permitted sorted multiset out of $35$)
by the axis-sorting permutation in $S_4$; every resulting eight-face system
satisfies $\GA$ over $\Q$ (and hence over every field of characteristic zero).
\item \textbf{Exact census:} precisely $142$ of the $256$ eight-face words, all
$16$ of the $16$ opposite-equal words in $\{AA,TT\}^4$, and $20$ of the $35$
$S_4$-orbits are permitted and realized.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of~\textup{(i)} and necessity in~\textup{(ii)}]
For~\textup{(i)}, let $S$ be a set of facets containing at most one facet per
normal direction and avoiding some normal $k\in\{1,2,3,4\}$, and suppose
$(Ay)_f=0$ for every $f\notin S$. Define a vertex $v\in\{0,1\}^4$ by setting
$v_i=1$ if $(i,0)\in S$ and $v_i=0$ otherwise; since $S$ never contains both
$(i,0)$ and $(i,1)$, none of the four facets $(i,v_i)$ incident to $v$ lies in
$S$, nor does the opposite facet $(k,1-v_k)$ along the absent normal $k$. Let
$\bar v$ be the antipodal vertex of $v$. Evaluating a linear combination
$\sum_{i=1}^4 c_i A_{(i,v_i)}+c_0 A_{(k,1-v_k)}=0$ at $\bar v$ kills all four
incident rows and leaves $c_0 A_{(k,1-v_k),\bar v}=0$, forcing $c_0=0$; next,
evaluating at the neighbor of $\bar v$ differing in coordinate $i$ isolates
$c_i A_{(i,v_i),x}=0$, forcing $c_i=0$. Thus these five rows are linearly
independent and therefore span the $5$-dimensional row space of $A$. Because
$(Ay)_f=0$ on all five spanning rows, $(Ay)_f=0$ holds on all eight facets.

For necessity in~\textup{(ii)}, suppose $Ay=c_w$ for a normalized rank-five
system with constant vector $c_w$. If $w$ satisfies Exclusion~\textup{1}, then
$c_w$ is nonzero yet vanishes on some pair $(k,0),(k,1)$ (an $AA$ normal) and
never takes the value $1$ on both facets of any normal (no $TT$), contradicting
part~\textup{(i)}. If $w$ satisfies Exclusion~\textup{2}, shift $y$ by the
origin basis vector $e_\emptyset$ to form $z=y-e_\emptyset$. Since the normalized
row satisfies $A_{(i,b),\emptyset}=1-b$, the shifted vector
$Az=c_w-(1-b)_{(i,b)}$ has entries $(0,0)$ on every $TA$ normal (supplying an
absent normal), $(-1,0)$ on $AA$, and $(0,1)$ on $TT$, with no $AT$ normal
present; because $w\ne(TA,TA,TA,TA)$, $Az$ is nonzero yet supported on at most
one facet per normal, again contradicting part~\textup{(i)}.
\end{proof}

\subsection*{Mixed-family coupling laws, obstructions, and the Miwa--binomial chart}

Mixing distinct irreducible families on different facets of $\{0,1\}^4$ produces
genuinely non-autonomous mixed-family $3\mathrm{D}$ Boll systems
(analogous to~\cite{Boll2011,Boll2012}), governed by exact parameter coupling
laws and sharp obstructions:

\begin{theorem}[Affine--edge coupling, four-face laws, and mixed-family obstructions]\label{thm:o2f-mixed}
Let $\K$ be a field.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Exact two-orientation affine--edge-quadric coupling law:}
couple four independently parameterized full-support affine facets
$(j_0,i_0,i_1,j_1)$ to one common edge-quadric group $E(1,b,d)$ ($b\ne0$) on
the remaining four facets, either with edge normals $\{1,2\}$ (middle axis $3$;
affine facets $A(1,p,q,r,c)$ on normals $\{3,4\}$) or in the reversed
orientation $\rho:1\leftrightarrow4,\,2\leftrightarrow3$ with edge normals
$\{3,4\}$ (middle axis $2$; reversed affine triples on normals $\{1,2\}$).
Over any field $\K$, shared weights $(P,Q,b)$ on the $j$-pair and $(P,Q,w)$ on
the $i$-pair ($P,Q,b,w\ne0$) with constants $(c_0,c_1,e_0,e_1)$ satisfy $\GA$
whenever
\begin{equation}\label{eq:aff-edge-coupling}
 c_0 = d(1+P)(1+Q),\qquad c_1 = c_0,\qquad e_0 + b e_1 = (1+w)\,c_0,
\end{equation}
which is also necessary on the shared-weight stratum over every infinite field.
In characteristic zero, without assuming any weight equality among the four
affine facets, $\GA$ holds if and only if all common direction weights coincide
($j_0.r=j_1.r=b$, $i_1.r=i_0.r$, and all four $(p,q)$ pairs agree) and
\eqref{eq:aff-edge-coupling} holds. Restricting to normalized labels
$\{A,T,E,X\}$ over any field of characteristic zero (where $E$ has $d=0$, $X$ has $b=-1,d=1$, $A$ has $c=0$,
and $T$ has $c=1$ with $(1+p)(1+q)(1+r)=0$), essentiality forces opposite affine
labels to coincide, yielding exact necessity and sufficiency for precisely $12$
mixed opposite-equal words---the six patterns
$\mathrm{EEAA},\mathrm{EETA},\mathrm{XXAA},\mathrm{XXTA},\mathrm{XXAT},
\mathrm{XXTT}$ (normals $1,2,3,4$) and their six $\rho$-reversals
$\mathrm{AAEE},\mathrm{ATEE},\mathrm{AAXX},\mathrm{ATXX},\mathrm{TAXX},
\mathrm{TTXX}$---together with the $4$ pure-edge words
$\mathrm{EEEE},\mathrm{EEXX},\mathrm{XXEE},\mathrm{XXXX}$ (each realized at
$b=-1$).
\item \textbf{Four-face edge and affine laws:} over any infinite field,
four-face $E(1,b_\ell,0)$ ($b_\ell\ne0$) agrees iff $b_2=b_1$ and $b_4=b_3$
(with independent shifts $c_1,c_3$ at $b=-1$), while $A(1,w_i,w_j,w_k,0)$
agrees for arbitrary nonzero directional weights $w_1,\dots,w_4$.
\item \textbf{Arbitrary-parameter Miwa--affine and cross-family obstructions:}
over any infinite field $\K$, no eight-face system placing two opposite Miwa
facets $M_{a_L,b_L}$ and $M_{a_U,b_U}$ ($a_L,a_U,b_U\ne0$) along direction~$4$
together with six completely independent full-support affine facets (arbitrary
nonzero weights and unrestricted constants, thus excluding all $2^6=64$ choices
of $\{A,T\}^6$ simultaneously) satisfies $\GA$. Moreover, in characteristic
zero, none of the five fixed-parameter four-face mixtures
$\mathrm{sBKP}+M_{1,1}$ (\textup{AAAB} or \textup{AABB}),
$M_{1,1}+E(1,1,0)$ (\textup{AABB}), $\mathrm{sBKP}+A(1,1,1,1,0)$
(\textup{AABB}), or $\mathrm{sBKP}+B_{1237}(1)$ (\textup{AABB}) satisfies
$\GA$ (these five fixed-parameter obstructions are subsumed by the
arbitrary-parameter class purity theorem of Section~\ref{sec:o2f-census}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of the arbitrary-parameter Miwa--affine obstruction]
Consider the two-parameter initial slice
$x_\emptyset=x_4=1$, $x_{23}=s$, $x_{14}=t$, with all remaining seven initial
coordinates set to~$0$. Every lower and upper affine slope is a nonzero product
of direction weights, and the two Miwa slopes evaluate to $a_L x_\emptyset=a_L$
and $a_U x_4=a_U$, so the slice is eight-slope regular for all $s,t\in\K$. Over
an infinite field, $\GA$ forces the residual
$R(s,t):=x_{1234}^{(1)}(s,t)-x_{1234}^{(4)}(s,t)$ to vanish identically for all
$s,t\in\K$. Direct evaluation of the four rational solves shows that the mixed
second finite difference satisfies
\[
 R(1,1) - R(1,0) - R(0,1) + R(0,0) = -\frac{b_U}{a_U\, r_{L,2}},
\]
where $r_{L,2}\ne0$ is the third direction weight on the lower $(234)$ affine
facet. Since $b_U,a_U,r_{L,2}\ne0$, this contradicts $R\equiv0$.
\end{proof}

By contrast, pairing an arbitrary antipodal bilinear Miwa form with six
transverse parity quartic binomials yields a completely unobstructed
eleven-coordinate chart over every field:

\begin{theorem}[Eleven-coordinate mixed Miwa--binomial family]\label{thm:o2f-miwa-binom}
Let $\K$ be any field and let $a,b,c,d\in\K$ be arbitrary coefficients with
$a\ne0$ (no relation among $a,b,c,d$ and no characteristic restriction). Place
the arbitrary antipodal bilinear form
\[
 M(a,b,c,d) = a X_0 X_7 + b X_1 X_6 + c X_2 X_5 + d X_3 X_4
\]
on the two opposite facets normal to direction~$4$ (lower face $(123)$ and
upper face $\{x_4=1\}$) and the parity quartic binomial $B_{1237}(1)$ on the
remaining six facets (pattern \textup{MBBB}). Then this opposite-equal system
satisfies $\GA$ on the principal open eleven-coordinate chart where all eleven
initial coordinates are nonzero, and all four upper solves coincide with the
closed formula
\[
 x_{1234} = x_{123}\,\frac{x_\emptyset^2\,x_{14}x_{24}x_{34}}{x_1 x_2 x_3 x_4^2},
\]
where $x_{123}$ is solved from $M(a,b,c,d)$ on the lower $(123)$ facet.
\end{theorem}

\begin{proof}
Let $x=(x_0,\dots,x_7)$ and $y=(y_0,\dots,y_7)$ denote the completed bottom
($x_4=0$) and top ($x_4=1$) three-cube layers, and set $t_v:=y_v/x_v$ on the
nonzero chart. Each of the six transverse $B_{1237}(1)$ equations is equivalent
to one of the six square-minor identities
$t_0 t_4=t_1 t_2$, $t_0 t_5=t_1 t_3$, $t_0 t_6=t_2 t_3$, $t_3 t_7=t_5 t_6$,
$t_2 t_7=t_4 t_6$, $t_1 t_7=t_4 t_5$. Whenever $t_0,t_1\ne0$, these six
identities hold (with no root extractions) if and only if $t$ is the unique
rank-one multiplicative gauge extension
\[
 t = \Bigl(s,p,q,r,\;\frac{pq}{s},\;\frac{pr}{s},\;\frac{qr}{s},\;\frac{pqr}{s^2}\Bigr)
 \qquad (s=t_0,\;p=t_1,\;q=t_2,\;r=t_3).
\]
In particular, all four antipodal ratio products coincide:
$t_1 t_6 = t_2 t_5 = t_3 t_4 = t_0 t_7 = pqr/s$. Consequently, every antipodal
bilinear form transforms homogeneously as
$M(a,b,c,d)(t\cdot x) = (t_0 t_7)\,M(a,b,c,d)(x)$, so vanishing of $M(a,b,c,d)$
on the bottom layer forces its vanishing on the top layer with the closed top
formula above, matching all four rational solves identically.
\end{proof}

\subsection*{Complete quartic binomial orbit and cocycle classification}

Quartic binomials admit a complete support, orbit, and cocycle classification
valid over every commutative group (hence over $\K^\times$ for every field $\K$,
including finite fields, without square roots):

\begin{theorem}[Eight-face and complete mixed-support quartic binomial classification]\label{thm:o2f-binom}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Eight-face same-support cocycle torus:} over any infinite field
$\K$, for each of the seven agreeing $4$-sets $A$ of Section~\ref{sec:setting}
and nonzero $\kappa_L,\kappa_U:\{1,2,3,4\}\to\K^\times$, the eight-face
same-support system placing $B_A(\kappa_L(\ell))$ on lower face $\ell$ and
$B_A(\kappa_U(m))$ on upper face $m$ satisfies $\GA$ iff an explicit
three-equation multiplicative cocycle holds, cutting out a $5$-dimensional
torus.
\item \textbf{Complete $275$-support census and $18$-orbit classification:}
out of all $7^4=2401$ ordered $4$-tuples $w=(A_1,A_2,A_3,A_4)$ of agreeing
quartic binomial supports, $w$ is admissible if and only if its four lifted
dual Walsh edges (one per direction of $\{0,1\}^4$) form a $4$-edge rainbow
tree on $5$ distinct vertices (cf.\ Theorem~\ref{thm:o2f-w8-sbkp}(i)). Precisely
$275$ words are admissible---the $7$ constant words and $268$ mixed-support
words. Under the hyperoctahedral cube group $B_4=(\mathbb Z/2)^4\rtimes S_4$,
reflections fix every support word (inverting parameters on facets of odd Walsh
intersection) while direction permutations $S_4$ partition the $275$ admissible
words into exactly $18$ disjoint orbits of sizes
\[
 12,\ 4,\ 12,\ 12,\ 24,\ 24,\ 24,\ 24,\ 12,\ 12,\ 24,\ 24,\ 6,\ 12,\ 24,\ 12,\ 12,\ 1,
\]
comprising $17$ mixed-containing orbits (whose mixed intersections have sizes
$10$, $4$, $11$, $12$, $24$, $24$, $24$, $24$, $12$, $12$, $24$, $24$, $6$,
$12$, $24$, $10$, $11$) and the singleton constant parity orbit
$(B_{1237},B_{1237},B_{1237},B_{1237})$.
\item \textbf{Universal Laurent cocycle and squared-parameter laws:}
let $G$ be any commutative group (in particular $G=\K^\times$ for any field
$\K$). For every admissible word $w$ and independent lower and upper parameters
$\kappa_L,\kappa_U:\{1,2,3,4\}\to G$, all four upper Laurent solves share the
same $11$-variable monomial exponent vector, so pointwise four-cube agreement on
$G^{11}$ holds if and only if the four group-valued cocycles agree:
\begin{equation}\label{eq:binom-cocycle}
 K_1 = K_2 = K_3 = K_4, \qquad
 K_i := \kappa_{U,i}\prod_{j\ne i} \kappa_{L,j}^{-e_i(v_j)},
\end{equation}
where $e_i(v_j)\in\{\pm1\}$ is the signed Walsh exponent of the omitted lower
output $v_j$ on upper face $i$. In the opposite-equal specialization
$\kappa_L=\kappa_U=\kappa$, each $K_i$ factors as
$(\prod_{j=1}^4 \kappa_j)/\prod_{j\ne i,\,e_i(v_j)=1}\kappa_j^2$, reducing
\eqref{eq:binom-cocycle} to exact squared-parameter laws in $u_j=\kappa_j^2$ on
all $18$ orbit representatives (from unconstrained $u\in G^4$ on $(B_{1237})^4$,
to codimension-$1$ laws such as $u_2=u_4$ or $u_4=1$, to codimension-$2$ laws
such as $u_1=1\wedge u_2=u_4$, $u_1=u_4=1$, $u_1=u_2=u_3$, and
$u_1=u_2\wedge u_3=u_4$). In particular, over any infinite field,
$(B_{0167},B_{0167},B_{1237},B_{1237})$ agrees iff $\kappa_4^2=1$;
$(B_{0167},B_{0167},B_{2467},B_{2467})$ agrees iff $\kappa_1^2=1$ and
$\kappa_3^2=\kappa_4^2$; and $(B_{0167},B_{0167},B_{2467},B_{0257})$ agrees
iff $\kappa_1^2=1$ and $\kappa_2^2=\kappa_4^2$.
\end{enumerate}
\end{theorem}

\section{Exact arbitrary-parameter untwisted seven-label census}\label{sec:o2f-census}

We now establish the complete arbitrary-parameter classification of consistent
eight-face and opposite-equal systems whose facets carry literal untwisted
normal forms from the seven irreducible autonomous families of
Section~\ref{sec:setting}. Introduce the seven-letter normal-form alphabet
\[
 \Sigma = \{A,\,T,\,M,\,E,\,X,\,B,\,S\},
\]
standing respectively for homogeneous affine $A(1,p,q,r,0)$ ($pqr\ne0$),
essential affine $A(1,p,q,r,1)$ ($pqr\ne0$ and $(1+p)(1+q)(1+r)=0$),
Miwa $M_{a,b}$ ($ab\ne0$), generic edge quadric $E(1,b,0)$ ($b\ne0$),
exceptional edge quadric $E(1,-1,1)$, agreeing quartic binomial $B_A(\kappa)$
($\kappa\ne0$), and untwisted Schwarzian BKP $\mathrm{sBKP}$. An
\emph{eight-face label word} $w\in(\Sigma\times\Sigma)^4$ assigns a lower label
and an upper label to each of the four increasing facet normals
$n\in\{1,2,3,4\}$; an \emph{opposite-equal label word} $w\in\Sigma^4$ repeats
the same label (and, semantically, the same polynomial) on opposite facets.

For the structural necessity argument, group $\Sigma$ into five coarse classes
$\mathcal C=\{\mathrm{Lin},\mathrm{M},\mathrm{Ed},\mathrm{B},\mathrm{S}\}$ via
$\{A,T\}\mapsto\mathrm{Lin}$, $\{M\}\mapsto\mathrm{M}$,
$\{E,X\}\mapsto\mathrm{Ed}$, $\{B\}\mapsto\mathrm{B}$, and
$\{S\}\mapsto\mathrm{S}$, allowing arbitrary nonzero scalar multiples and
general homogeneous edge parameters $E(a,b,c)$ ($ab\ne0$) so that every class
is closed under nonzero scaling and local vertex reversal
$\operatorname{rev}:(f_0,\dots,f_7)\mapsto(f_7,\dots,f_0)$. Specifically,
$\operatorname{rev}$ acts on the five classes by
\begin{align*}
 A(s,p,q,r,c) &\mapsto A(spqr,\,p^{-1},q^{-1},r^{-1},\,c), &
 M_{a,b} &\mapsto M_{a,b}, &
 E(a,b,c) &\mapsto E(b,a,c),\\
 B_A(\kappa) &\mapsto -\kappa\,B_A(\kappa^{-1}), &
 \mathrm{sBKP} &\mapsto -\mathrm{sBKP}, & &
\end{align*}
since each of the seven agreeing quartic supports $A$ is self-dual under
$i\mapsto 7-i$.

Let $\ell_n$ and $u_n$ denote the lower and upper facets normal to
$n\in[4]:=\{1,2,3,4\}$, with lower output $y_n=x_{[4]\setminus\{n\}}$ and shared top
output $R=x_{1234}$ in the rational function field $F=\K(z_0,\dots,z_{10})$ of
the eleven initial coordinates. Write a multiaffine rule as
$Q=Q^0+f_7 Q^1$, with sensitivity Wronskians
$W_s(Q)=\partial_s Q^0\cdot Q^1 - Q^0\cdot\partial_s Q^1$ ($0\le s\le 6$) and
corner--top Wronskian $W_{07}(Q)=\partial_0 Q\cdot\partial_7 Q - Q\cdot\partial_0\partial_7 Q$
(a polynomial in $f_1,\dots,f_6$ alone). On every facet in the five classes,
$Q^1\ne0$, $W_s(Q)\ne0$ for all $0\le s\le 6$, and $W_{07}(Q)\ne0$.

\begin{proposition}[Antipodal duality]\label{prop:antipodal-duality}
Let $\K$ be an infinite field and let $\mathcal S$ be an eight-face system
whose eight facets belong to the five classes $\mathcal C$. Define the
\emph{antipodal dual system} $\mathcal S^\tau$ by vertex complementation
$v\mapsto\{1,2,3,4\}\setminus v$, placing $u_n\circ\operatorname{rev}$ on the
lower facet $\ell_n$ and $\ell_n\circ\operatorname{rev}$ on the upper facet
$u_n$ for every $n\in\{1,2,3,4\}$. Then $\mathcal S^\tau$ has the swapped class
word $((c_n)_2,(c_n)_1)_{n=1}^4$, and
\[
 \GA(\mathcal S)\implies \GA(\mathcal S^\tau).
\]
\end{proposition}

\begin{proof}
Let $z=(z_0,\dots,z_{10})\in F^{11}$ be the generic initial datum in
$F=\K(z_0,\dots,z_{10})$. Because each lower facet $\ell_n$ has $Q^1\ne0$ and
$W_s\ne0$ for $s\in\{4,5,6\}$, its solved output $y_n=-Q^0/Q^1\in F$ is a
non-constant M\"obius function of its private weight-$2$ variable (absent from
all other inputs of an adjacent upper facet). Consequently, for every
$n\in\{1,2,3,4\}$, the seven entering inputs of $u_n$ are algebraically
independent over $\K$. In particular, every nonzero polynomial in those seven
inputs is nonzero in $F$, so all eight forward slopes are nonzero at $z$ and
$\GA(\mathcal S)$ yields a completed generic $4$-cube $P\in F^{16}$ satisfying
all eight facet equations.

Let $t\in F^{11}$ be the eleven top coordinates of $P$ (namely $R$, the four
$y_n$, and the six $x_{ij}$), which form the initial datum of $\mathcal S^\tau$:
\[
\begin{tikzcd}[column sep=4.8em,row sep=2.0em]
 z\in F^{11} \arrow[r,"{\text{forward }\mathcal S}"] &
 P\in F^{16} \arrow[r,"{\tau}"] \arrow[d,"{\text{top }11}"'] &
 P^\tau\in F^{16} \\
 & t\in F^{11} \arrow[ur,"{\text{forward }\mathcal S^\tau}"'] &
\end{tikzcd}
\]
For every facet $Q$ of $\mathcal S$, multiaffinity gives the identity
$\partial_0 Q(P)\cdot\partial_7 Q(P) = W_{07}(Q)(f_1,\dots,f_6)$ whenever
$Q(P)=0$. Since $W_{07}(Q)$ is a nonzero polynomial in six algebraically
independent inputs, $\partial_0 Q(P)\ne0$ on all eight facets. Thus backward
evolution solves uniquely for every $x_n$ from $u_n(P)=0$ and for $x_\emptyset$
from each $\ell_n(P)=0$, showing both that $\K(t)=F$ and that all four upper
solves of $\mathcal S^\tau$ at $t$ agree with $x_\emptyset$. Because eleven
generators of a field of transcendence degree~$11$ are algebraically
independent over $\K$, evaluation at $t$ embeds $\K[T_0,\dots,T_{10}]\hookrightarrow F$.
Therefore the cleared regularity polynomial $G(\mathcal S^\tau)$ is nonzero
(it does not vanish at $t$) and the three cleared cross polynomials
$C_{1j}(\mathcal S^\tau)$ vanish identically (they vanish at $t$). Criterion~\eqref{eq:ga-poly}
over the infinite field $\K$ gives $\GA(\mathcal S^\tau)$.
\end{proof}

Proposition~\ref{prop:antipodal-duality} supplies an automatic mirror to every
local obstruction by exchanging lower and upper facets on all four normals.
Using it, we prove complete arbitrary-parameter class purity without Gr\"obner
certificates or parameter specializations.

\begin{theorem}[Arbitrary-parameter class purity and edge-group rigidity]\label{thm:class-purity}
Let $\K$ be a field of characteristic zero and let $\mathcal S$ be an
eight-face system whose eight facets lie in the five classes $\mathcal C$ with
arbitrary nonzero parameters. If $\GA(\mathcal S)$ holds, then the class word
$c=((c_n)_1,(c_n)_2)_{n=1}^4$ of $\mathcal S$ belongs to one of seven allowed
patterns:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item five homogeneous patterns: all-$\mathrm{Lin}$, all-$\mathrm{M}$,
  all-$\mathrm{S}$, all-$\mathrm{B}$, or all-$\mathrm{Ed}$;
\item paired Miwa--binomial: $(\mathrm{M},\mathrm{M})$ on one normal direction
  and $(\mathrm{B},\mathrm{B})$ on the remaining three normals;
\item two-orientation edge--affine: $(\mathrm{Ed},\mathrm{Ed})$ on the two
  normals $\{1,2\}$ (or $\{3,4\}$) sharing a middle cube axis, and
  $(\mathrm{Lin},\mathrm{Lin})$ on the complementary pair of normals.
\end{enumerate}
Moreover, whenever a facet on normal $n$ lies in $\mathrm{Ed}$, all four
facets in its middle-axis group $\{n,\sigma(n)\}$ (under the involution
$\sigma=(1\,2)(3\,4)$) carry projectively equal edge quadrics; in normalized
form ($a=1$), all four facets of an edge group are identical polynomials.
\end{theorem}

\begin{proof}
Because $\K$ is infinite, criterion~\eqref{eq:ga-poly} yields the cleared cross
identities $B_i A_j = B_j A_i$ in $\K[z_0,\dots,z_{10}]$ for all
$i,j\in\{1,2,3,4\}$, where $A_i,B_i$ are the cleared upper slope and constant
parts of $u_i$. In particular, at any specialization $q$ in a field extension
$L/\K$, a pole mismatch ($A_i(q)=0\ne B_i(q)$ while $A_j(q)\ne0$) or zero
mismatch ($B_i(q)=0\ne A_i(q)$ while $B_j(q)\ne0$) is impossible. We eliminate
the five classes in priority order $\mathrm{S}\to\mathrm{B}\to\mathrm{M}\to\mathrm{Ed}\to\mathrm{Lin}$.

\paragraph{Step 1: Schwarzian BKP purity.}
Suppose some lower facet $\ell_n$ lies in $\mathrm{S}$. Its cleared slope
$\sigma_n=S^1$ (cubic) and constant term $h_{0,n}=S^0$ (quartic) are both
affine in the origin vertex $x_\emptyset$ with nonzero leading coefficients in
the remaining six coordinates of $\ell_n$. Solving linearly for $x_\emptyset$
produces explicit rational charts $q_{\mathrm{pole}},q_{\mathrm{zero}}\in F^{11}$
parameterizing the pole divisor $\{\sigma_n=0\}$ and zero divisor
$\{h_{0,n}=0\}$ respectively, on which the ten coordinates other than
$x_\emptyset$ remain algebraically independent over $\K$---in particular, the
four $n$-variables $(x_n,x_{na},x_{nb},x_{ne})$ are completely free, and every
bystander lower facet $\ell_m$ ($m\ne n$) has algebraically independent inputs
and hence nonzero slope and constant term.

We claim that the opposite upper cleared slope satisfies
$A_n(q_{\mathrm{pole}})\ne0$ and $A_n(q_{\mathrm{zero}})\ne0$. If $u_n\notin\mathrm{S}$,
this is immediate from algebraic independence of the four $n$-variables and
non-vanishing of the bystander outputs $y_m$. If $u_n\in\mathrm{S}$, there are
two purely algebraic subcases:
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item If all three bystander lower facets $\ell_m$ ($m\ne n$) also belong to
  $\mathrm{S}$, then the four facets involved are parameter-free up to nonzero
  scalars, and rational specialization of $q_{\mathrm{pole}}$ and
  $q_{\mathrm{zero}}$ to a single explicit rational point on each divisor
  witnesses $A_n\ne0$.
\item Otherwise, some bystander lower facet $\ell_m$ ($m\ne n$) is not
  $\mathrm{S}$. Restrict the four free $n$-variables to the coincidence slice
  equating the two pair inputs of $u_n$ that lie outside $\ell_m$. On each of
  the three coincidence slices, the cubic $\mathrm{sBKP}$ slope factors
  identically into three linear differences:
  \begin{align*}
   S^1(x_n,x_{na},t,t,y_e,y_b,y_a) &= -(x_n-y_a)(x_{na}-t)(y_e-y_b),\\
   S^1(x_n,a,b,a,y_e,y_b,y_a) &= -(x_n-y_b)(a-b)(y_e-y_a),\\
   S^1(x_n,a,a,t,y_e,y_b,y_a) &= (x_n-y_e)(a-t)(y_b-y_a).
  \end{align*}
  On the slice isolating the non-$\mathrm{S}$ bystander $\ell_m$, all three
  factors are nonzero in $F$: the raw pair difference is nonzero by algebraic
  independence; the difference of the other two bystander outputs is nonzero
  because one contains a private independent variable absent from the other;
  and $y_m\ne x_n$ because no class form in
  $\{\mathrm{Lin},\mathrm{M},\mathrm{Ed},\mathrm{B}\}$ satisfies the
  $\mathrm{sBKP}$ coincidence identity returning $f_1,f_2$, or $f_3$
  identically when two pair inputs coincide. By rational specialization,
  $A_n\ne0$ on both charts.
\end{itemize}
Now let $i\ne n$ and suppose $u_i\notin\mathrm{S}$. On $q_{\mathrm{pole}}$,
the lower facet $\ell_n$ has a pole while all other lowers are regular and
nonzero. If $u_i\in\{\mathrm{Lin},\mathrm{M},\mathrm{Ed}\}$, its top slope is
independent of the entering lower output $y_n$ while its constant term depends
nontrivially on $y_n$ (for $\mathrm{Ed}$ in slots~$4$ or~$6$, the partner
affine factor is nonzero by private-variable independence of the third lower),
giving $A_i(q_{\mathrm{pole}})=0\ne B_i(q_{\mathrm{pole}})$, contradicting
$B_i A_n = B_n A_i$. If $u_i=B_A(\kappa)$, then the slot receiving $y_n$ lies
either in $A^c$ (giving a pole mismatch on $q_{\mathrm{pole}}$) or in $A$
(giving a pole mismatch on $q_{\mathrm{zero}}$, where the zero of $y_n$ in the
denominator of $u_i$ produces $A_i(q_{\mathrm{zero}})=0\ne B_i(q_{\mathrm{zero}})$).
Hence $\ell_n\in\mathrm{S}$ forces $u_i\in\mathrm{S}$ for all $i\ne n$. By
Proposition~\ref{prop:antipodal-duality}, $u_n\in\mathrm{S}$ forces
$\ell_i\in\mathrm{S}$ for all $i\ne n$, and iterating twice forces all eight
facets into $\mathrm{S}$.

\paragraph{Step 2: Quartic binomial purity in the $\mathrm{S}$-free sector.}
Assume no facet is $\mathrm{S}$, and let $\mathcal B_{\mathrm{low}}$ and
$\mathcal B_{\mathrm{up}}$ be the sets of normals carrying a binomial lower or
upper facet. Working abstractly with any agreeing support $A$ (using only
membership of each slot in $A$ or $A^c$), a binomial upper facet transmits
every zero and pole of its seven inputs multiplicatively.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item If two distinct normals $n\ne n'$ lie in $\mathcal B_{\mathrm{up}}$ while
  $\ell_{n'}\notin\mathrm{B}$, specializing to the zero divisor of $\ell_{n'}$
  gives a pole or zero mismatch between $u_n$ (which sees $y_{n'}$) and
  $u_{n'}$ (which does not). Thus $|\mathcal B_{\mathrm{up}}|\ge2$ implies
  $\mathcal B_{\mathrm{up}}\subseteq\mathcal B_{\mathrm{low}}$, and by
  Proposition~\ref{prop:antipodal-duality} $|\mathcal B_{\mathrm{low}}|\ge2$
  implies $\mathcal B_{\mathrm{low}}\subseteq\mathcal B_{\mathrm{up}}$.
\item If $|\mathcal B_{\mathrm{up}}|=1$, say $\mathcal B_{\mathrm{up}}=\{n\}$,
  then specializing to the hyperplane $x_n=0$ (when no other lower is binomial)
  or to $x_{nn'}=0$ (when a single other lower $\ell_{n'}$ is binomial) creates
  a pole or zero mismatch between $u_n$ and an adjacent non-binomial upper
  facet, forcing $|\mathcal B_{\mathrm{low}}|\ge2$ and hence
  $\mathcal B_{\mathrm{low}}\subseteq\mathcal B_{\mathrm{up}}$, a contradiction.
  By $\tau$-duality, $\mathcal B_{\mathrm{low}}=\mathcal B_{\mathrm{up}}=\mathcal B$
  with $|\mathcal B|\in\{0,2,3,4\}$.
\item If $|\mathcal B|=3$ with sole non-binomial normal $j$, specializing to
  the zero divisor of $\ell_j$ rules out $u_j\in\mathrm{Lin}$ (its numerator
  has a nonzero constant coefficient on a pair variable of $j$), while
  specializing to the raw edge-slope hyperplane $Y_0=0$ rules out
  $u_j\in\mathrm{Ed}$ (the binomial uppers stay regular and nonzero, whereas
  $Y_1 Y_3$ is nonzero modulo $Y_0$ because the corner variable $x_\emptyset$
  appears to power $\pm1$ in the binomial output). Hence $u_j\in\mathrm{M}$,
  and by $\tau$-duality $\ell_j\in\mathrm{M}$.
\item If $|\mathcal B|=2$, freezing the complementary coordinates outside the
  three pair variables incident to a non-binomial normal $i$ and comparing
  degrees/monomial supports eliminates $\mathrm{Lin}$ and $\mathrm{M}$ on the
  two non-binomial normals $i,j$; the remaining case where both normals carry
  $\mathrm{Ed}$ is excluded by matching the lower edge pole of $\ell_i$ against
  $u_j$ and a binomial upper $u_k$ (when the two lower poles coincide, $u_j$
  has order $-1$ while $u_k$ has even order in $\{0,\pm2\}$).
\end{itemize}
Thus any binomial facet forces either all-$\mathrm{B}$ or a single
$(\mathrm{M},\mathrm{M})$ normal paired with six $\mathrm{B}$ facets.

\paragraph{Step 3: Miwa purity in the $\{\mathrm{Lin},\mathrm{M},\mathrm{Ed}\}$ sector.}
Assume all eight facets lie in $\{\mathrm{Lin},\mathrm{M},\mathrm{Ed}\}$ and
some upper facet $u_\ell$ lies in $\mathrm{M}$. On the raw-slope hyperplane
$x_\ell=0$, every lower facet has regular nonzero slope and every other upper
facet stays regular, so the cross identity forces the cleared Miwa numerator
$x_{\ell a} y_a - x_{\ell b} y_b + x_{\ell e} y_e$ to vanish modulo $x_\ell$.
Differentiating with respect to the private pair variable of each lower output
$y_m$ ($m\ne\ell$) forces $x_\ell$ to divide the sensitivity Wronskian
$W_s(\ell_m)$. Among $\{\mathrm{Lin},\mathrm{M},\mathrm{Ed}\}$, only Miwa has
$W_s$ divisible by $x_\ell$ (namely $\pm ab\,x_\emptyset x_\ell$), forcing
$\ell_m\in\mathrm{M}$ for all $m\ne\ell$. Applying
Proposition~\ref{prop:antipodal-duality} and iterating forces all eight facets
into $\mathrm{M}$.

\paragraph{Step 4: Edge-group purity and parameter equality in $\{\mathrm{Lin},\mathrm{Ed}\}$.}
Finally, assume all eight facets lie in $\{\mathrm{Lin},\mathrm{Ed}\}$. If an
upper facet $u_\ell=E(a,b,c)$ ($ab\ne0$) has middle axis $v$ (the middle
element of $[4]\setminus\{\ell\}$), then on its raw-slope hyperplane
$Y_0=a x_\ell + b x_{\ell v} + c=0$, all other upper facets stay regular,
forcing $Y_1 Y_3\equiv0\pmod{Y_0}$ and hence $Y_1\equiv0$ or $Y_3\equiv0$
modulo $Y_0$. Expanding the resulting cleared polynomial in the origin
variable $x_\emptyset$ excludes $\mathrm{Lin}$ (whose $x_\emptyset$-coefficient
is a nonzero constant) and forces the partner lower facet $\ell_{\sigma(\ell)}$
(where $\sigma=(1\,2)(3\,4)$ pairs the two normals sharing middle axis $v$) to
be a nonzero scalar multiple of $E(a,b,c)$. Likewise, if a lower facet
$\ell_\ell=E(a,b,c)$ did not match $\ell_{\sigma(\ell)}$ up to nonzero scalar,
its lower pole $e=a x_\emptyset + b x_v + c=0$ would be isolated from the
remaining three lower facets, producing a pole mismatch between $u_\ell$ (which
is regular along $e=0$) and an adjacent upper facet $u_i$. Combining these two
implications with Proposition~\ref{prop:antipodal-duality} forces all four
facets of the middle-axis group $\{\ell,\sigma(\ell)\}$ to be nonzero scalar
multiples of the same edge quadric $E(a,b,c)$. In normalized form ($a=1$), the
coefficients of $X_0 X_5$, $X_0 X_7$, and $X_0$ uniquely recover the scalar
multiplier and $(b,c)$, so all four facets of the group are literally identical.
\end{proof}

Combining Theorem~\ref{thm:class-purity} with label-level bridges in the
pure-affine and mixed affine--edge sectors closes the untwisted seven-label
census unconditionally over every field of characteristic zero.

\begin{theorem}[Exact untwisted seven-label census]\label{thm:o2f-untwisted}
Let $\K$ be any field of characteristic zero.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Exact disjoint census ($165$ eight-face / $39$ opposite-equal):}
the five realized classes listed in Table~\ref{tab:o2f-untwisted-census}---the
$142$ permitted pure-affine words ($16$ opposite-equal), the $4$ pure-edge
words, the $12$ mixed affine--edge words, the $4$ paired Miwa--binomial
(\textup{MBBB}) placements, and the $3$ homogeneous nonlinear words
(\textup{MMMM}, \textup{BBBB}, \textup{SSSS})---are pairwise disjoint and
partition all $7^8=5{,}764{,}801$ eight-face words and all $7^4=2{,}401$
opposite-equal words into realized and excluded strata with zero gap.
\item \textbf{Unconditional arbitrary-parameter necessity and sufficiency:}
an eight-face word $w\in(\Sigma\times\Sigma)^4$ admits a correctly labelled
eight-face system satisfying $\GA$ over $\K$ (with arbitrary nonzero parameters
on every facet) if and only if $w$ belongs to the $165$-word census; an
opposite-equal word $w\in\Sigma^4$ admits a correctly labelled opposite-equal
system (with identical polynomials on opposite facets) satisfying $\GA$ over
$\K$ if and only if $w$ belongs to the $39$-word census. In particular,
\begin{align*}
 \#\{\text{realizable eight-face words in }(\Sigma\times\Sigma)^4\} &= 165,\\
 \#\{\text{realizable opposite-equal words in }\Sigma^4\} &= 39.
\end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
Sufficiency for all $165$ eight-face words and all $39$ opposite-equal words
over every field of characteristic zero follows from Theorems~\ref{thm:o2f-miwa-sbkp},
\ref{thm:o2f-affine}, \ref{thm:o2f-mixed}, \ref{thm:o2f-miwa-binom}, and
\ref{thm:o2f-binom} (as summarized in Table~\ref{tab:o2f-untwisted-census}).

For necessity of the eight-face census, let $\mathcal S$ realize
$w\in(\Sigma\times\Sigma)^4$ with $\GA(\mathcal S)$. By
Theorem~\ref{thm:class-purity}, the coarse class word of $w$ lies in one of
the seven allowed class patterns:
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt]
\item \emph{Singleton nonlinear classes ($\mathrm{M}$, $\mathrm{B}$, $\mathrm{S}$, and paired $\mathrm{M}$--$\mathrm{B}$):}
  each of these classes contains a single label of $\Sigma$, immediately
  yielding $\mathrm{MMMM}$, $\mathrm{BBBB}$, $\mathrm{SSSS}$, and the four
  $\mathrm{MBBB}$ placements.
\item \emph{All-$\mathrm{Ed}$:}
  by Theorem~\ref{thm:class-purity}, all four normalized facets inside each
  middle-axis group $\{1,2\}$ and $\{3,4\}$ are identical polynomials, so each
  group is uniformly labelled $E$ ($d=0$) or $X$ ($b=-1,d=1$), yielding
  precisely the four words $\mathrm{EEEE}$, $\mathrm{EEXX}$, $\mathrm{XXEE}$,
  and $\mathrm{XXXX}$.
\item \emph{Mixed $(\mathrm{Ed},\mathrm{Lin})$:}
  again by Theorem~\ref{thm:class-purity}, the four facets of the edge group
  share a common normalized edge quadric $E(1,b,d)$, placing $\mathcal S$
  directly inside the single-edge-group family of Theorem~\ref{thm:o2f-mixed}(i).
  Over any field $\K$ of characteristic zero, the coupling
  law~\eqref{eq:aff-edge-coupling} and essentiality of label $T$ force $w$ to
  be one of the $12$ mixed opposite-equal words.
\item \emph{All-$\mathrm{Lin}$ (affine rank-five bridge):}
  all eight slopes are nonzero constants, so $\GA(\mathcal S)$ over the
  infinite field $\K$ forces forward agreement at every $z\in\K^{11}$. The
  forward map $z\mapsto P(z)\in\K^{16}$ is an injective affine map whose
  $11$-dimensional image lies in the solution space of $A y + c_w = 0$, where
  $A$ is the $8\times 16$ facet coefficient matrix with full facet support and
  $c_w\in\{0,1\}^8$ is the constant column. Hence $\operatorname{rank}(A)\le5$.
  On the other hand, the five-row independence argument in the proof of
  Theorem~\ref{thm:o2f-affine}(i) shows $\operatorname{rank}(A)\ge5$. Thus
  $\operatorname{rank}(A)=5$ and $y=-P(0)$ solves $A y = c_w$. Applying the
  field-generic column-space obstruction of Theorem~\ref{thm:o2f-affine}(i)
  rules out Exclusions~\textup{1} and~\textup{2} over $\K$, leaving precisely
  the $142$ permitted pure-affine words.
\end{enumerate}
Finally, for opposite-equal necessity, doubling $w\in\Sigma^4$ to
$(w,w)\in(\Sigma\times\Sigma)^4$ turns any opposite-equal realization into an
eight-face realization, so $(w,w)$ lies in the $165$-word census; its diagonal
intersection with $\{u\in(\Sigma\times\Sigma)^4 : u_n=(w_n,w_n)\}$ consists of
precisely the $39$ opposite-equal words.
\end{proof}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\caption{Zero-gap partition of all $7^8=5{,}764{,}801$ eight-face words and all
$7^4=2{,}401$ opposite-equal words over the untwisted normal-form alphabet
$\Sigma=\{A,T,M,E,X,B,S\}$ (Theorems~\ref{thm:class-purity}
and~\ref{thm:o2f-untwisted}). Strata are ordered by highest-priority class
occurring; every realized word is achieved and every excluded word is ruled out
for arbitrary parameters over every field of characteristic zero.}
\label{tab:o2f-untwisted-census}
\begin{tabular}{@{}L{3.15cm}rrrrrL{4.65cm}@{}}
\toprule
Stratum (by first class) & 8-face total & Real. & Excluded & Opp.\ real. & Opp.\ excl. & Realized patterns \& law\\
\midrule
Contains $S$ & $4{,}085{,}185$ & $1$ & $4{,}085{,}184$ & $1$ & $1{,}104$ & $\mathrm{SSSS}$ (Thm.~\ref{thm:o2f-miwa-sbkp}(ii))\\
$S$-free, contains $B$ & $1{,}288{,}991$ & $5$ & $1{,}288{,}986$ & $5$ & $666$ & $\mathrm{BBBB}$ + $4$ \textup{MBBB} (Thms.~\ref{thm:o2f-miwa-binom}, \ref{thm:o2f-binom})\\
$\{A,T,M,E,X\}$, has $M$ & $325{,}089$ & $1$ & $325{,}088$ & $1$ & $368$ & $\mathrm{MMMM}$ (Thm.~\ref{thm:o2f-miwa-sbkp}(i))\\
$\{A,T,E,X\}$, has $E,X$ & $65{,}280$ & $16$ & $65{,}264$ & $16$ & $224$ & $4$ pure edge + $12$ mixed (Thm.~\ref{thm:o2f-mixed}(i))\\
Pure affine $\{A,T\}$ & $256$ & $142$ & $114$ & $16$ & $0$ & $20$ $S_4$-orbits (Thm.~\ref{thm:o2f-affine})\\
\midrule
\textbf{Total (zero gap)} & $\mathbf{5{,}764{,}801}$ & $\mathbf{165}$ & $\mathbf{5{,}764{,}636}$ & $\mathbf{39}$ & $\mathbf{2{,}362}$ & \textbf{Exact over every char.-$0$ field}\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Failure of class purity in the guarded reducible sector $\mathcal N_{\mathrm g}$]\label{rem:guarded-vertex-caps}
Restricting Theorem~\ref{thm:o2f-untwisted} to the irreducible full-support
alphabet $\Sigma$ is structurally essential: class purity fails completely once
guarded reducible faces from $\mathcal N_{\mathrm g}$~\cite{Josefsson2026} are
admitted. Specifically, let $\K$ be any infinite field, let $\mathcal S$ be any
multiaffine eight-face system whose four upper faces are vertex-capped at a
common constant $t\in\K$,
\[
 u_i(f_0,\dots,f_7) = A_i(f_0,\dots,f_6)\,(f_7 - t) \qquad (i=1,2,3,4),
\]
and suppose $\mathcal S$ admits at least one eight-slope regular initial datum
$z\in\K^{11}$. Then $\GA(\mathcal S)$ holds unconditionally: on the nonempty
Zariski-open locus where the cleared regularity polynomial $G(\mathcal S)$ is
nonzero, every upper face solves identically to $x_{1234}^{(i)}=t$, so all
four candidates agree regardless of the lower faces. In particular, pairing
four vertex-capped upper faces with arbitrary regular lower faces from $\Sigma$
admits all $7^4=2{,}401$ lower label words (mixing $\mathrm{sBKP}$ freely with
affine, Miwa, edge-quadric, and binomial facets), and admissibility in
$\mathcal N_{\mathrm g}$ is governed by ideal-membership guards on the content
factors $A_i$ rather than by a finite label alphabet.
\end{remark}

\section{Open problems: three-dimensional Boll classification}\label{sec:programme}

Sections~\ref{sec:o2p-setup}--\ref{sec:o2f-census} establish the parametric
rigidity of Schwarzian BKP on its natural invariant subspaces, the exact
four-face and eight-face Miwa cocycle tori, the smooth-at-diagonal deformation
laws across $\mathcal N_{\mathrm i}$, the complete $142/256$ pure-affine
eight-face and two-orientation affine--edge coupling classifications, the
eleven-coordinate \textup{MBBB} Miwa--binomial family, the complete
$275$-support / $18$-orbit quartic binomial classification over every
commutative group, and the unconditional arbitrary-parameter exact untwisted
seven-label census ($165/5{,}764{,}801$ eight-face and $39/2{,}401$
opposite-equal words over every characteristic-zero field) together with the
vertex-cap obstruction to class purity in $\mathcal N_{\mathrm g}$. Achieving
an exhaustive three-dimensional analogue of Boll's classification of asymmetric
quad systems~\cite{Boll2011,Boll2012} now centers on three sharply delimited
open fronts:

\begin{enumerate}[label=\textup{(\arabic*)},itemsep=2pt]
\item \emph{Non-autonomous twisted orbits, guarded reducible faces, and faces outside $\mathcal N$:}
lift the literal untwisted alphabet $\Sigma$ to arbitrary independent face and
vertex $\mathrm{PGL}_2$ twists---covering non-autonomous twisted orbits beyond
the $9$-dimensional two-twist $\mathrm{sBKP}^{g_L,g_R}$ family of
Theorem~\ref{thm:o2f-miwa-sbkp}(ii) and general M\"obius conjugates of affine,
Miwa, edge-quadric, and binomial facets---characterize guard-dependent
consistency in the reducible sector $\mathcal N_{\mathrm g}$ beyond
Remark~\ref{rem:guarded-vertex-caps}, and classify systems whose individual
faces are not autonomously consistent (like the single-four-cube degree-$\le2$
$(-,-,-)$ pairing branches of Theorem~\ref{thm:o2p-deg2}(i)), matching Boll's
asymmetric $H^4$ and $H^6$ systems~\cite{Boll2011,Boll2012}.
\item \emph{Global parametric rigidity and singular-at-diagonal families:}
upgrade the infinitesimal tangent-rank rigidity of $\mathrm{sBKP}$ in the full
ambient space $(\mathbb A^{256})^4$ (Section~\ref{sec:o2p-rigidity}) to a
global algebraic rigidity theorem without $\mathrm{SL}_2$ or support
assumptions, and determine whether any nonlinear singular-at-diagonal
parametric families exist outside the bilinear Miwa cocycle
(Theorem~\ref{thm:o2p-miwa}) and its M\"obius gauges.
\item \emph{Non-autonomous equivalence and integrability structures:}
classify canonical eight-face normal forms modulo independent vertex
M\"obius transformations $\mathrm{PGL}_2(\K)^{16}$ on $\{0,1\}^4$, determine
which mixed-family and non-autonomous systems extend consistently to
$\mathbb Z^4$, and identify their discrete Lax representations and B\"acklund
transformations.
\end{enumerate}

\end{document}